\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{hyperref}

\hypersetup{
  hidelinks,
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
}
\ifdefined
\else
  \AtBeginDocument{%
  }
\fi

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\RS}{\mathrm{RS}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\charF}{\operatorname{char}}
\newcommand{\spanF}{\operatorname{span}}

\newcommand{\ag}{\operatorname{agree}}

\title{\bfseries From Two Words to Many: Concrete Reed--Solomon Proximity Gaps Beyond the Johnson Bound}
\author{Jonas Hertner\\[2pt]\small\texttt{jonashertner@pm.me}}
\date{15~December 2026}

\begin{document}
\maketitle

\begin{abstract}
A verifier can combine several Reed--Solomon words into one random word. How often can the combination agree with a low-degree polynomial when the original words have no large set of coordinates on which they all decode together?

We show that a bound for two words suffices for any number of rows. Suppose that on every restriction of the domain at a fixed agreement threshold $T$, scalar lists have size at most $L$ and every pair without common agreement admits at most $P$ successful affine shifts. Whenever $P < q$, $LP \le q$, and $\binom{L+1}{2} < q$, every $m$-tuple of words has at most $L$ simultaneous decodings, and for any tuple without common agreement, both a uniform linear combination and an affine combination with its first coefficient fixed to one pass with probability at most $P/q$. The reduction is characteristic-free and requires only elementary linear algebra.

We then supply explicit, restriction-monotone inputs $(L, P_*)$ strictly beyond the Johnson bound $1 - \sqrt{\rho}$ using first-order jet interpolation and univariate resultants under the characteristic guard $(2B_1 - 1)L_0 < K < \charF(\F_q)$. At block length $n = 2^{18}$ and rate $1/2$ with $77{,}070$ errors, the resulting zero-extra-sample combination bound yields at least $128.85$~bits over the degree-six KoalaBear extension ($128.00$~bits through $77{,}459$ errors), $134.91$~bits over the cubic Goldilocks extension, and $198.91$~bits over a $256$-bit prime field. All main theorems in Sections~2 through~5 and all $56$ concrete field cells of Table~\ref{tab:benchmarks} are formally verified in Lean~4.36.0 and cross-checked in exact integer arithmetic by a companion script.
\end{abstract}

\section{When Can Two Errors Hide Each Other?}
\label{sec:intro}

Hash-based succinct proofs such as FRI~\cite{BBHR18}, DEEP-FRI~\cite{BGKS20}, STIR~\cite{ACFY24}, and WHIR~\cite{ACFY25} commit to several tables of field elements, each claimed to be the evaluation of a low-degree polynomial. Checking every table separately would multiply verification work by the number of tables. Instead, the verifier samples random field elements, folds all tables into a single combined word, and tests only that combination. What can the verifier conclude if the combined word is close to a Reed--Solomon codeword?

\begin{example}[Two errors hiding each other over $\F_{11}$]
\label{ex:f11}
Evaluate polynomials of degree $< K = 2$ on $D = \{0, 1, 2, 3, 4, 5\} \subset \F_{11}$, requiring at least $T = 5$ agreements (at most $e = 1$ error). Consider the two words
\[
  u_0 = (1, 1, 0, 0, 0, 0), \qquad u_1 = (1, 2, 0, 0, 0, 0).
\]
Neither word passes on its own: four entries are zero, so any line agreeing with five entries must vanish identically, leaving two errors at coordinates $0$ and $1$. Now form the shifted combination $u_0 + z u_1 = (1 + z, 1 + 2z, 0, 0, 0, 0)$. At $z = 10 \equiv -1 \pmod{11}$, the error at coordinate~$0$ cancels; at $z = 5$, the error at coordinate~$1$ cancels. These two values of $z$ are the only successful challenges.
\end{example}

Each passing challenge in Example~\ref{ex:f11} has a legitimate low-degree explanation (the zero polynomial), yet the two explanations use different sets of five coordinates. With $m$ input words instead of two, a verifier needs to know two things: first, whether combining many rows creates more ways for errors to cancel; and second, how many accidental cancellations can occur for a single pair beyond the classical Johnson radius $1 - \sqrt{\rho}$~\cite{Joh62,GS99,BCIKS23}.

\subsection{Setup, Core Definitions, and Scope of the Promise}

Let $\F = \F_q$ be a finite field of size $q$ and characteristic $p = \charF(\F)$. Fix an evaluation domain $D \subseteq \F$ of size $n = |D|$ and integers $1 \le K \le T \le n$. Write $\rho = K/n$ for the rate, $e = n - T$ for the error threshold, and $d = T - K + 1$ for the agreement excess above $K - 1$. The Reed--Solomon code of dimension $K$ on a subset $S \subseteq D$ is
\[
  \RS[\F, S, K] = \bigl\{(f(x))_{x \in S} : f \in \F[X],\ \deg(f) < K\bigr\}.
\]
For any word $w : D \to \F$ and polynomial $f \in \F[X]$, let $\ag_S(w, f) = \{x \in S : f(x) = w(x)\}$.

\begin{definition}[Closeness, list size, and common agreement]
\label{def:ca}
Fix $S \subseteq D$ with $|S| \ge T$.
\begin{enumerate}[label=(\alph*),itemsep=2pt]
  \item A word $w : D \to \F$ is \emph{$T$-close on $S$} if there exists $f \in \F[X]$ with $\deg(f) < K$ and $|\ag_S(w, f)| \ge T$; otherwise $w$ is \emph{far on $S$}. The \emph{scalar list} of $w$ on $S$ is
  \[
    \mathcal{L}_S(w) = \bigl\{f \in \F[X] : \deg(f) < K,\ |\ag_S(w, f)| \ge T\bigr\}.
  \]
  \item A tuple of words $u = (u_0, \dots, u_{m-1}) \in (\F^D)^m$ has \emph{common agreement} (or \emph{correlated agreement}) on $S$ if there exist polynomials $f_0, \dots, f_{m-1} \in \F[X]$ of degree $< K$ and a single subset $A \subseteq S$ of size $|A| \ge T$ such that $f_i(x) = u_i(x)$ for every $i \in \{0, \dots, m-1\}$ and every $x \in A$.
\end{enumerate}
\end{definition}

Common agreement is a property of the $\F$-linear span $V = \spanF(u_0, \dots, u_{m-1}) \subseteq \F^D$, because taking the same linear combination of the witnessing polynomials $(f_0, \dots, f_{m-1})$ decodes every vector in $V$ on the same set $A$.

\paragraph{Distinction between two experiments.}
Our main theorems address $m$-tuples $u = (u_0, \dots, u_{m-1})$ satisfying the global promise that $u$ has \emph{no common $T$-agreement set anywhere on $D$}. They bound the probability that a random scalar linear combination $\sum_{i=0}^{m-1} r_i u_i$ or scalar affine combination $u_0 + \sum_{i=1}^{m-1} r_i u_i$ is $T$-close on $D$. A stronger guarantee (often called exact-support or mutual correlated agreement on every witness set) requires every large agreement set of a combined word to lift back to the original rows even when those rows share another common set elsewhere. We prove the global-promise statement here, and likewise distinguish scalar multipliers $r_i \in \F_q$ from position-dependent affine combiners $\alpha + \beta X$~\cite{CWYZ26}.

\subsection{Why This Matters to a Cryptographer}

Recent asymptotic breakthroughs~\cite{BCPZZ26,Jer26,HKS26} establish list decoding and proximity gaps arbitrarily close to capacity $1 - \rho$ in large characteristic, while concrete studies~\cite{Gab26,DKT26} sharpen explicit constants beyond the Johnson bound. For an engineer configuring a proof system, two concrete quantities decide whether the random-combination step clears a $2^{-128}$ target: the explicit upper bound $P_*$ on the number of passing shifts, and the actual prime-power cardinality $q$ of the deployed field.

Consider the half-rate benchmark $n = 2^{18} = 262{,}144$, $K = 2^{17} = 131{,}072$, and $e = 77{,}070$ ($\delta = e/n \approx 0.2940$, strictly above the Johnson bound $1 - 1/\sqrt{2} \approx 0.2929$). Our elementary order-$1$ elimination (Theorem~\ref{thm:master}) yields the upper bounds
\[
  P_* = 152{,}374{,}954{,}626{,}661{,}915 \le 2^{57.09}, \qquad
  L = 119{,}614{,}112 \le 2^{26.84}, \qquad
  L P_* \le 2^{83.92}.
\]
The same integer pair $(L, P_*)$ immediately certifies concrete zero-extra-sample combination bounds across deployed cryptographic fields, independently of the number of rows $m$:
\begin{itemize}[itemsep=2pt]
  \item On $186$-bit $\mathrm{KoalaBear}^6$ ($p = 2^{31} - 2^{24} + 1$, $q = p^6 \approx 2^{185.9321}$), the $2^{-128}$ cutoff $\lfloor q / 2^{128} \rfloor$ is $274{,}980{,}728{,}111{,}395{,}087$. Our bound $P_*$ clears this cutoff with $122.6 \times 10^{15}$ shifts to spare, giving $P_*/q \le 2^{-128.85}$ at $e = 77{,}070$ ($128.33$~bits at $e = 77{,}332$, and $128.00$~bits through $e = 77{,}459$), while rates $1/4$, $1/8$, and $1/16$ reach $130.90$, $132.30$, and $133.18$~bits.
  \item On $\mathrm{Goldilocks}^3$ ($p = 2^{64} - 2^{32} + 1$, $q = p^3$ slightly below $2^{192}$), the same theorem clears $134.91$~bits at $e = 77{,}070$, clears $134.07$ to $139.25$~bits across all four rates at $n = 2^{18}$, and also clears $130.40$ to $135.25$~bits across all four rates at $n = 2^{20}$.
  \item On a $256$-bit prime field such as $\mathrm{secp256k1}$ ($q = 2^{256} - 2^{32} - 977$), every row from $n = 2^{18}$ through $n = 2^{24}$ ($16.77$~million points) clears $186.40$ to $203.25$~bits.
\end{itemize}
These bounds govern the random linear and affine combination experiments under Definition~\ref{def:ca} and do not by themselves establish a complete end-to-end protocol security proof. Because every step from Section~\ref{sec:reduction} through Table~\ref{tab:benchmarks} uses elementary algebra and is formally checked in Lean~4.36.0, every reported integer bound carries an independent machine-checked certificate.

\subsection{Notation and Roadmap}

We reserve $m$ strictly for the number of interleaved words (rows) and $\mu$ strictly for the interpolation multiplicity. Table~\ref{tab:notation} collects the global symbols.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning \\
\midrule
$\F = \F_q$, $p = \charF(\F)$ & Finite field of cardinality $q$ and prime characteristic $p$ \\
$D \subseteq \F$, $n = |D|$ & Evaluation domain and block length \\
$K$, $\rho = K/n$ & Message dimension (polynomials of degree $< K$) and code rate \\
$T$, $e = n - T$, $d = T - K + 1$ & Agreement threshold, error count, and excess above $K - 1$ \\
$m$ & Number of interleaved input words (rows) $u_0, \dots, u_{m-1}$ \\
$L$, $P$ & Uniform scalar list and affine-pair bounds on subsets $S \subseteq D$ ($|S| \ge T$) \\
$\mu$, $B_1$, $L_0$, $A_*$ & Interpolation multiplicity, $Y_1$-cap, total jet cap, and bilateral $z$-cap \\
\bottomrule
\end{tabular}
\caption{Global notation. We separate the row count $m$ from the interpolation multiplicity $\mu$ throughout.}
\label{tab:notation}
\end{table}

Section~\ref{sec:reduction} proves the characteristic-free multi-row reduction from pairs to arbitrary $m$-row linear and affine combinations (Theorem~\ref{thm:reduction}). Section~\ref{sec:ck} develops nested-cap order-$1$ jet interpolation with the bilateral $z$-degree cap $A_*$, the corrected finite-point Cauchy--Kowalewski lift, and single-basepoint avoidance over an infinite extension (Lemmas~\ref{lem:gu1}--\ref{lem:avoid}). Section~\ref{sec:elim} proves the elementary univariate-resultant elimination bounds, including the valuation-ring $\varepsilon$-perturbation and the unified regular count $P_*$ without separate leading-coefficient peeling (Lemmas~\ref{lem:shave}, \ref{lem:eps}, and~\ref{lem:tree}; Theorems~\ref{thm:list}, \ref{thm:pair}, and~\ref{thm:master}). Section~\ref{sec:bench} traces one complete certificate by hand and reports concrete benchmarks across four real cryptographic fields (Table~\ref{tab:benchmarks}). Section~\ref{sec:boundaries} establishes the adaptive $s$-OOD transfer, a matching $(e + 1)/q$ lower bound (tight to $1 + 2^{-36}$ at five samples on $\mathrm{Goldilocks}^2$), and the general small-characteristic non-uniqueness boundary. Section~\ref{sec:related} compares our results with prior literature, Section~\ref{sec:conclusion} concludes by answering the verifier's question from page one, and Appendix~\ref{app:formal} documents the Lean~4.36.0 formalization and exact reproduction steps.

\section{From Two Words to Many: The Lossless Multi-Row Lift}
\label{sec:reduction}

We begin with the reduction that organizes the entire paper. It assumes nothing about how the two-word bound $P$ or the scalar list bound $L$ is obtained, only that both hold uniformly on every punctured domain $S \subseteq D$ with $|S| \ge T$ (keeping the agreement threshold $T$ fixed when coordinates are deleted). Because the proof uses only linearity and restriction closure, it holds in every characteristic and applies identically to any family of linear evaluation codes closed under domain restriction.

\begin{theorem}[Lossless pair-to-$m$-row reduction]
\label{thm:reduction}
Let $D \subseteq \F_q$ and $1 \le K \le T \le |D|$. Let $L, P \ge 1$ be integers such that on every subset $S \subseteq D$ with $|S| \ge T$:
\begin{enumerate}[label=(\roman*),itemsep=2pt]
  \item every word $w : D \to \F_q$ satisfies $|\mathcal{L}_S(w)| \le L$; and
  \item for every pair $a, b : D \to \F_q$ without common agreement on $S$, at most $P$ shifts $z \in \F_q$ make $a + z b$ $T$-close on $S$.
\end{enumerate}
Suppose that
\begin{equation}
\label{eq:lift_cond}
  P < q, \qquad L P \le q, \qquad \binom{L + 1}{2} < q.
\end{equation}
Then the following three conclusions hold for every integer $m \ge 1$ and every tuple $u = (u_0, \dots, u_{m-1}) \in (\F_q^D)^m$:
\begin{enumerate}[label=(\alph*),itemsep=2pt]
  \item \emph{Interleaved list bound:} For every tuple $u$ (with or without common agreement), the number of tuples $(f_0, \dots, f_{m-1}) \in \F_q[X]_{<K}^m$ agreeing simultaneously with $u$ on at least $T$ positions of $D$ is at most $L$.
  \item \emph{Uniform linear combinations:} If $u$ has no common agreement on $D$, then for uniform $r = (r_0, \dots, r_{m-1}) \in \F_q^m$,
  \[
    \Pr_{r \in \F_q^m}\!\left[\sum_{i=0}^{m-1} r_i u_i \text{ is $T$-close on $D$}\right] \le \frac{P}{q}.
  \]
  \item \emph{Uniform affine combinations:} If $u = (u_0, u_1, \dots, u_{m-1})$ has no common agreement on $D$, then for uniform $(r_1, \dots, r_{m-1}) \in \F_q^{m-1}$,
  \[
    \Pr_{r_1, \dots, r_{m-1} \in \F_q}\!\left[u_0 + \sum_{i=1}^{m-1} r_i u_i \text{ is $T$-close on $D$}\right] \le \frac{P}{q}.
  \]
\end{enumerate}
\end{theorem}

This theorem tells us exactly which two integers a verifier needs from coding theory: a uniform scalar list bound $L$ and a uniform affine-pair bound $P$ across punctured domains. Notice that the probability bound is $P/q$ in both the linear and the affine experiments, with no loss in $m$, no extra projective point $P + 1$, no $q - 1$ denominator, and no quadratic field condition $\binom{P+1}{2} \le q$.

\begin{proof}
We establish four short claims in order.

\paragraph{Claim 1: Part (a) holds on every $S \subseteq D$ with $|S| \ge T$.}
Suppose for contradiction that some tuple $u = (u_0, \dots, u_{m-1})$ admitted $L + 1$ distinct simultaneous decoding tuples $F^{(1)}, \dots, F^{(L+1)} \in \F_q[X]_{<K}^m$ on $S$. For each pair $1 \le i < j \le L + 1$, the difference $F^{(i)} - F^{(j)}$ is nonzero, so the linear equation $\sum_{\ell=0}^{m-1} r_\ell (F_\ell^{(i)} - F_\ell^{(j)}) = 0$ defines a proper linear subspace of $\F_q^m$ of size at most $q^{m-1}$. By a union bound over all $\binom{L+1}{2} < q$ pairs, there exists $r \in \F_q^m$ for which the $L + 1$ projected polynomials $\sum_{\ell=0}^{m-1} r_\ell F_\ell^{(i)}$ are pairwise distinct. Each of them agrees with $\sum_{\ell=0}^{m-1} r_\ell u_\ell$ on at least $T$ positions of $S$, contradicting hypothesis~(i).

\paragraph{Claim 2: Projective pair bound without adding $1$.}
Let $S \subseteq D$ have $|S| \ge T$, and let $a, b : D \to \F_q$ have no common agreement on $S$. We show that at most $P$ projective directions $[\alpha : \beta] \in \PP^1(\F_q)$ make $\alpha a + \beta b$ $T$-close on $S$. Because $P < q$, hypothesis~(ii) guarantees some shift $z_{\mathrm{far}} \in \F_q$ for which $b' = a + z_{\mathrm{far}} b$ is far on $S$. Change coordinates in the two-dimensional coefficient space by setting $a' = b$ and $b' = a + z_{\mathrm{far}} b$ (this invertible change of coefficient coordinates works even if $a$ and $b$ are linearly dependent). The pair $(a', b')$ spans the same subspace as $(a, b)$, so it also has no common agreement on $S$. In the new coefficient coordinates, the direction $[0 : 1]$ gives the far word $b'$, while every other projective direction has a unique representation $[1 : z]$ corresponding to $a' + z b'$. Applying hypothesis~(ii) to $(a', b')$ gives at most $P$ close projective directions in total.

\paragraph{Claim 3: Every span without common agreement contains a far word.}
Let $V \subseteq \F_q^D$ be a subspace without common agreement on $D$. We show by induction on $\dim_{\F_q}(V)$ that $V$ contains a far word on $D$. The case $\dim V = 0$ is vacuous (the zero subspace has common agreement), $\dim V = 1$ holds by definition of common agreement, and $\dim V = 2$ follows immediately from Claim~2 because $P < q < q + 1$.

Now assume $\dim V = r \ge 3$. Choose a codimension-$2$ subspace $W \subset V$ with basis $w_1, \dots, w_{r-2}$, and complete it to a basis of $V$ with two vectors $a, b \in V$. There are exactly $q + 1$ hyperplanes $H_{[\alpha : \beta]} = W + \F_q(\alpha a + \beta b)$ passing through $W$, indexed by $[\alpha : \beta] \in \PP^1(\F_q)$. If a hyperplane $H_{[\alpha : \beta]}$ has common agreement on $D$, then restricting its witnessing polynomials to $w_1, \dots, w_{r-2}$ produces a simultaneous decoding tuple $\phi = (f_1, \dots, f_{r-2})$ for $(w_1, \dots, w_{r-2})$ on $D$. By Claim~1, there are at most $L$ such tuples $\phi$.

For a fixed tuple $\phi$, let $S_\phi \subseteq D$ be the set of \emph{all} positions $x \in D$ where $f_j(x) = w_j(x)$ simultaneously for every $j \in \{1, \dots, r-2\}$. Then $|S_\phi| \ge T$. The pair $(a, b)$ cannot have common agreement on $S_\phi$, because any common decoding of $(a, b)$ on a $T$-subset $A \subseteq S_\phi$ would combine with $\phi$ to give common agreement for all of $V = \spanF(w_1, \dots, w_{r-2}, a, b)$ on $A$. On the other hand, if $H_{[\alpha : \beta]}$ has common agreement witnessed by $\phi$ on some $T$-subset $A' \subseteq D$, then $A' \subseteq S_\phi$ by maximality of $S_\phi$, so $\alpha a + \beta b$ is $T$-close on $S_\phi$. By Claim~2 applied to $(a, b)$ on $S_\phi$, at most $P$ projective directions $[\alpha : \beta]$ can use this $\phi$. Summing over all at most $L$ choices of $\phi$, at most $L P \le q < q + 1$ hyperplanes through $W$ have common agreement on $D$. Choose one remaining hyperplane $H$ without common agreement; by the induction hypothesis applied to $H$ (of dimension $r - 1$), $H \subset V$ contains a far word $v$.

\paragraph{Claim 4: Linear and affine bounds.}
Let $V = \spanF(u_0, \dots, u_{m-1})$. By Claim~3, $V$ contains a far word $v$ on $D$. Partition $V$ into the $|V|/q$ parallel lines $w + \F_q v$. Since $v$ is far, no pair $(w, v)$ has common agreement on $D$, so hypothesis~(ii) gives at most $P$ close words on each line. Summing over all lines yields
\begin{equation}
\label{eq:close_V}
  |\{y \in V : y \text{ is $T$-close on $D$}\}| \le \frac{P}{q} |V|.
\end{equation}
Since the linear evaluation map $r \mapsto \sum_{i=0}^{m-1} r_i u_i$ maps $\F_q^m$ surjectively onto $V$, every fiber has identical size $q^m / |V|$, proving part~(b).

For part~(c), let $W' = \spanF(u_1, \dots, u_{m-1}) \subseteq V$. The affine combination $u_0 + \sum_{i=1}^{m-1} r_i u_i$ is uniform on the coset $u_0 + W'$. We consider three exhaustive cases:
\begin{itemize}[itemsep=2pt]
  \item If $W' = V$, then $u_0 + W' = V$, and~\eqref{eq:close_V} immediately yields probability at most $P/q$.
  \item If $W'$ contains a far word $v$, partition the coset $u_0 + W'$ into parallel lines $(u_0 + w) + \F_q v$ of size $q$. Each line contains at most $P$ close words by hypothesis~(ii), so the fraction of close words in $u_0 + W'$ is at most $P/q$.
  \item Otherwise, $u_0 \notin W'$ (so $W'$ has codimension~$1$ in $V$ and $|V| = q |W'|$) and every word in $W'$ is $T$-close on $D$. Decompose $V$ into the $q$ cosets of $W'$:
  \[
    V = W' \sqcup \bigsqcup_{c \in \F_q^\times} (c u_0 + W').
  \]
  Multiplication by a nonzero scalar $c \in \F_q^\times$ maps $u_0 + W'$ bijectively onto $c u_0 + W'$ and preserves $T$-closeness. Hence all $q - 1$ nonzero cosets contain the exact same number $B$ of close words. Counting close words in $V$ and applying~\eqref{eq:close_V} gives
  \[
    |W'| + (q - 1) B \le \frac{P}{q} |V| = P |W'|,
  \]
  and therefore $(q - 1) B \le (P - 1) |W'|$. Since $P < q$, we have $(P - 1) q = P q - q < P q - P = P (q - 1)$, whence $B / |W'| \le (P - 1)/(q - 1) \le P / q$.
\end{itemize}
This completes the proof of part~(c) and Theorem~\ref{thm:reduction}.
\end{proof}

\begin{example}[Exhaustive check over $\F_5$]
\label{ex:f5}
Take $\F_5$, $n = 4$, $K = 1$ (constant polynomials), and $T = 3$. Modulo constant shifts, words correspond to $\F_5^3$ ($125$ elements). Exhaustive enumeration over all subsets $S \subseteq \{0, 1, 2, 3\}$ of sizes $3$ and $4$ confirms $L = 1$ (any two $3$-sets intersect) and $P = 2$ uniformly across every restriction. On the full domain, $17$ of the $125$ quotient words are close ($17/125 = 0.136 \le 2/5$), and among all nonzero cosets of quotient hyperplanes the worst coset has $4$ close words out of $25$ ($4/25 = 0.16 \le 2/5$). Both counts are consistent with the upper bound $2/5$ of Theorem~\ref{thm:reduction}.
\end{example}

\section{Jet Interpolation and the Cauchy--Kowalewski Lift}
\label{sec:ck}

Theorem~\ref{thm:reduction} reduces the entire multi-row soundness problem to supplying two concrete, restriction-monotone integers: a scalar list bound $L$ and an affine-pair bound $P$. To push strictly past the Johnson bound $1 - \sqrt{\rho}$ with elementary tools, we fit an order-$1$ \emph{jet} polynomial $Q(X, Y_0, Y_1)$ involving both the polynomial value $f(x)$ and its first derivative $f'(x)$.

Before writing the general formulas, consider how an equation $G(X, f(X), f'(X)) \equiv 0$ determines a polynomial $f$ of degree $< K$ from its value and slope at a single basepoint $x_*$. Expand $f(x_* + t) = y_0 + y_1 t + y_2 t^2 + \dots + y_{K-1} t^{K-1}$. Extracting the coefficient of $t$ in $G(x_* + t, f(x_* + t), f'(x_* + t)) \equiv 0$ yields
\[
  G_X(x_*, y_0, y_1) + y_1 G_{Y_0}(x_*, y_0, y_1) + 2 y_2 G_{Y_1}(x_*, y_0, y_1) = 0.
\]
Whenever the \emph{separant} $U = G_{Y_1}(x_*, y_0, y_1)$ is nonzero and $\charF(\F) > 2$, this linear equation uniquely solves for $y_2$ as a rational function of $(y_0, y_1)$. At step $k - 1$, the unknown $y_k$ enters for the first time with coefficient $k U$. Whenever $\charF(\F) > K - 1$ and $U \ne 0$, induction recovers \emph{every} remaining Taylor coefficient $y_2, \dots, y_{K-1}$ uniquely as a rational function of $(y_0, y_1)$ with denominator a power of $U$.

The counting problem therefore splits cleanly into two concrete tasks:
\begin{enumerate}[itemsep=2pt]
  \item For solutions with $G_{Y_1}(X, f, f') \not\equiv 0$ (regular solutions), pick a single basepoint $x_*$ where $U \ne 0$, substitute the reconstructed polynomial $f(x)$ into the agreement equations $f(x) = u_z(x)$, and eliminate $(y_0, y_1)$ using univariate resultants.
  \item For solutions with $G_{Y_1}(X, f, f') \equiv 0$ (singular solutions), pass directly to the $Y_1$-free resultant $\Res_{Y_1}(G, G_{Y_1}) = 0$ and apply the order-$0$ argument.
\end{enumerate}

\subsection{Nested-Cap Order-1 Jet Interpolation and Bilateral Degree Accounting}

Fix integers $K \ge 2$, $T \ge K$, multiplicity $\mu \ge 1$, and derivative cap $B_1 \ge 1$. Set the weighted degree ceiling $W = \mu T - 1$ and the support set
\[
  \mathcal{I} = \bigl\{(i, j) \in \N^2 : j \le B_1,\ (K - 1) i + (K - 2) j \le W\bigr\}.
\]
For each $(i, j) \in \mathcal{I}$, let $N_{ij} = \mu T - (K - 1) i - (K - 2) j \ge 1$ be the number of $X$-coefficients allowed on $Y_0^i Y_1^j$, and define the weighted order-$1$ jet space
\[
  \mathcal{V}(\mu, B_1) = \left\{\sum_{(i, j) \in \mathcal{I}} q_{ij}(X) Y_0^i Y_1^j : \deg_X(q_{ij}) < N_{ij}\right\}.
\]
Set $L_0 = \max_{(i, j) \in \mathcal{I}} (i + j)$ and $N = \dim_\F \mathcal{V}(\mu, B_1) = \sum_{(i, j) \in \mathcal{I}} N_{ij}$. If $Q \in \mathcal{V}(\mu, B_1)$ and $\deg(f) \le K - 1$, then $\deg(f') \le K - 2$, so the univariate evaluation $Q(X, f(X), f'(X))$ has degree at most $W = \mu T - 1$. Vanishing to order at least $\mu$ at $T$ agreement points therefore forces $Q(X, f(X), f'(X)) \equiv 0$.

The slope adds local constraints, but it also gives us many more coefficients to choose. The saving comes from the second-order zero of $Y_0 - y - t Y_1$ along every polynomial passing through $(x, y)$. What matters is whether the resulting number of unknowns exceeds the total cost over all nodes. Moreover, in the parametric affine-line setting ($y = u_0(x) + z u_1(x)$), budgeting the $z$-degree cap of $q_{ij}(z, X)$ as $A_* - (i + j)$ saves degrees on \emph{both} unknowns and local equations simultaneously.

\begin{lemma}[Local rank upper bound and bilateral parametric degree $A_*$]
\label{lem:gu1}
For each $(i, j) \in \mathcal{I}$, define the local constraint count
\begin{equation}
\label{eq:local_rank}
  C_{ij} = \bigl[\mu - \bigl(i + \min(i, B_1 - j)\bigr)\bigr]_+,
  \qquad C(\mu, B_1) = \sum_{(i, j) \in \mathcal{I}} C_{ij},
\end{equation}
where $[u]_+ = \max(0, u)$, together with the two $(i + j)$-weighted moments
\[
  S_N = \sum_{(i, j) \in \mathcal{I}} (i + j) N_{ij}, \qquad
  S_C = \sum_{(i, j) \in \mathcal{I}} (i + j) C_{ij}.
\]
\begin{enumerate}[label=(\alph*),itemsep=2pt]
  \item \emph{Local rank upper bound:} For every $(x, y) \in \F^2$, there exists a linear map $\Lambda_{x,y} : \mathcal{V}(\mu, B_1) \to \F^{C(\mu, B_1)}$ such that $\Lambda_{x,y}(Q) = 0$ implies $\operatorname{ord}_{X=x} Q(X, f(X), f'(X)) \ge \mu$ for every polynomial $f \in \F[X]$ with $f(x) = y$.
  \item \emph{Scalar interpolation:} Whenever $\Delta = N - n C(\mu, B_1) > 0$, for every subset $S \subseteq D$ with $|S| \le n$ and every word $w : D \to \F$, there exists a nonzero $Q \in \mathcal{V}(\mu, B_1)$ with total $(Y_0, Y_1)$-degree at most $L_0$ and $Y_1$-degree at most $B_1$ such that $Q(X, f(X), f'(X)) \equiv 0$ for every $f \in \mathcal{L}_S(w)$.
  \item \emph{Uniform bilateral parametric interpolation:} Whenever $\Delta = N - n C(\mu, B_1) > 0$, define
  \begin{equation}
  \label{eq:param_A}
    A_*(n, K, T, \mu, B_1) = \max\!\left(L_0,\ \left\lfloor \frac{S_N - n S_C}{\Delta} \right\rfloor\right).
  \end{equation}
  Then for \emph{every} subset $S \subseteq D$ with $|S| \le n$ and every pair $(u_0, u_1) \in (\F^D)^2$, there exists a nonzero polynomial $Q(z, X, Y_0, Y_1) \in \F[z] \otimes_\F \mathcal{V}(\mu, B_1)$ of $z$-degree at most $A_*(n, K, T, \mu, B_1)$ such that for every $z_0 \in \F$ and every $f \in \mathcal{L}_S(u_0 + z_0 u_1)$, we have $Q(z_0, X, f(X), f'(X)) \equiv 0$.
\end{enumerate}
\end{lemma}

We can now compare the global number of free coefficients directly against the constraint count across all nodes, and obtain a single uniform $z$-degree cap $A_*$ that works on every restriction $S \subseteq D$ simultaneously.

\begin{proof}
Fix any node $x \in S$ and set $t = X - x$, $H = Y_0 - y$ (with $y \in \F$ for parts~(a)--(b), or $y = u_0(x) + z u_1(x) \in \F[z]$ for part~(c)). For any polynomial $f$ with $f(x) = y$, reverse Taylor expansion around $x + t$ gives $f(x + t) - y = t f'(x + t) - t^2 V(t)$ for a polynomial $V(t)$. Working modulo $t^\mu$ with $Y_1$ and $V$ treated as independent indeterminates can only strengthen the vanishing requirement.

For each $(i, j) \in \mathcal{I}$, set $k_{ij} = \min(i, B_1 - j)$ and define the triangular centered basis element
\begin{equation}
\label{eq:tri_basis}
  M_{ij} = Y_1^j (H - t Y_1)^{k_{ij}} H^{i - k_{ij}}.
\end{equation}
Expanding $(H - t Y_1)^{k_{ij}}$ replaces $(i, j)$ by $(i - r, j + r)$ for $0 \le r \le k_{ij}$, which preserves the total degree $i + j$, satisfies $j + r \le B_1$, and strictly decreases the weight $(K - 1) i + (K - 2) j$ by $r$, so every term remains inside $\mathcal{I}$. The diagonal entry is $1$, and the change of basis between $\{H^i Y_1^j\}$ and $\{M_{ij}\}$ (together with its inverse) is independent of $z$ in centered coordinates.

Under $H = t Y_1 - t^2 V$, we have $H - t Y_1 = -t^2 V$ (order $\ge 2$ in $t$) and $H = t(Y_1 - t V)$ (order $\ge 1$ in $t$). Therefore $M_{ij}$ is divisible by $t^{2 k_{ij} + (i - k_{ij})} = t^{i + k_{ij}}$. Setting the first $C_{ij} = [\mu - i - k_{ij}]_+$ coefficients in $t$ of the multiplier of $M_{ij}$ to zero forces $\operatorname{ord}_{t=0} Q(x + t, f(x + t), f'(x + t)) \ge \mu$. Summing over $(i, j) \in \mathcal{I}$ yields the linear map $\Lambda_{x,y}$ into $\F^{C(\mu, B_1)}$, proving part~(a). Part~(b) follows immediately because $|S| C(\mu, B_1) \le n C(\mu, B_1) < N$.

For part~(c), seek $Q = \sum_{(i, j) \in \mathcal{I}} q_{ij}(z, X) Y_0^i Y_1^j$ with $\deg_X(q_{ij}) < N_{ij}$ and $\deg_z(q_{ij}) \le A_* - i - j$. Because $A_* \ge L_0 = \max_{\mathcal{I}} (i + j)$, every degree cap $A_* - i - j$ is nonnegative, giving exactly
\[
  \sum_{(i, j) \in \mathcal{I}} (A_* + 1 - i - j) N_{ij} = (A_* + 1) N - S_N
\]
scalar unknowns in $\F$. At a node $x \in S$ with $y = u_0(x) + z u_1(x)$, expanding $Y_0^a = (H + y)^a$ sends $q_{aj}(z, x + t) Y_0^a Y_1^j$ to terms $q_{aj}(z, x + t) \binom{a}{i} y^{a - i} H^i Y_1^j$ for $a \ge i$. Each contribution to the coefficient of $H^i Y_1^j$ has $z$-degree at most
\[
  (A_* - a - j) + (a - i) = A_* - i - j.
\]
Because the inverse triangular change from $\{H^i Y_1^j\}$ to $\{M_{ij}\}$ preserves $i + j$ and does not introduce $z$, the multiplier of $M_{ij}$ still has $z$-degree at most $A_* - i - j$. Requiring its first $C_{ij}$ coefficients in $t$ to vanish identically in $z$ therefore costs at most $(A_* + 1 - i - j) C_{ij}$ scalar linear equations over $\F$. Summing over $(i, j) \in \mathcal{I}$, each node imposes at most
\[
  \sum_{(i, j) \in \mathcal{I}} (A_* + 1 - i - j) C_{ij} = (A_* + 1) C(\mu, B_1) - S_C \ge 0
\]
scalar equations (nonnegative term by term since $i + j \le L_0 \le A_*$). Across all $|S| \le n$ nodes, the total number of equations is at most $|S|((A_* + 1) C - S_C) \le n((A_* + 1) C - S_C)$. By definition~\eqref{eq:param_A}, we have $A_* + 1 > (S_N - n S_C)/\Delta$, so
\[
  (A_* + 1) N - S_N - n\bigl((A_* + 1) C - S_C\bigr) = (A_* + 1)\Delta - S_N + n S_C > 0.
\]
Hence a nonzero $Q$ exists for every restriction $S \subseteq D$ with $|S| \le n$, completing the proof.
\end{proof}

\begin{remark}[Tightness of the local rank bound]
\label{rem:rank350}
At our worked parameters $n = 2^{18}, K = 2^{17}, e = 77{,}070, \mu = 14, B_1 = 3$, Lemma~\ref{lem:gu1}(a) gives $C(14, 3) = 350$ (larger than the order-$0$ count $\binom{15}{2} = 105$, compensated by a much larger unknown count $N = 92{,}647{,}094$). In fact $350$ is exact: substituting $f(t) = \lambda t + \nu t^2$ into $t^a M_{ij}$ ($0 \le a < \mu - i - k_{ij}$) yields $350$ distinct leading signatures $(-1)^{k_{ij}} t^{a + i + k_{ij}} \lambda^{i + j - k_{ij}} \nu^{k_{ij}}$, verified in \texttt{verify\_all.py}.
\end{remark}

\subsection{Finite-Point Cauchy--Kowalewski Lift and Basepoint Avoidance}

We now formalize the Taylor coefficient recursion sketched at the beginning of Section~\ref{sec:ck}. Let $k$ be a field of characteristic $\charF(k) > K - 1$. For $G \in k[z, X, Y_0, Y_1]$, write $\deg_z(G)$ for its $z$-degree, $\deg_{\mathrm{tot}}(G)$ for its total $(Y_0, Y_1)$-degree, and $\deg_{Y_1}(G)$ for its $Y_1$-degree. For any basepoint $x_* \in k$, denote $C_0(z, y_0, y_1) = G(z, x_*, y_0, y_1)$ and its separant $U(z, y_0, y_1) = \partial_{y_1} C_0(z, y_0, y_1)$.

\begin{lemma}[Finite-point Cauchy--Kowalewski lift and truncated-simplex degrees]
\label{lem:ck}
Let $K \ge 3$ and $\charF(k) > K - 1$. Let $G \in k[z, X, Y_0, Y_1]$ satisfy $\deg_z(G) \le a$, $\deg_{\mathrm{tot}}(G) \le \ell$ ($\ell \ge 1$), and $\deg_{Y_1}(G) \le b$ ($b \ge 1$). Fix $x_* \in k$.
\begin{enumerate}[label=(\alph*),itemsep=2pt]
  \item For every $2 \le j \le K - 1$, there exists an explicit polynomial $N_j \in k[z, y_0, y_1]$ satisfying
  \begin{align*}
    \deg_z(N_j) &\le (2j - 3) a, \qquad
    \deg_{\mathrm{tot}}(N_j) \le (2j - 3)(\ell - 1) + 1, \\
    \deg_{y_1}(N_j) &\le (2j - 3)(b - 1) + j,
  \end{align*}
  such that whenever $z_0 \in k$ and $f \in k[X]$ satisfy $G(z_0, X, f(X), f'(X)) \equiv 0$ and $U(z_0, f(x_*), f'(x_*)) \ne 0$, the Taylor coefficients $c_j = [t^j] f(x_* + t)$ obey
  \[
    U\bigl(z_0, f(x_*), f'(x_*)\bigr)^{2j - 3} c_j = N_j\bigl(z_0, f(x_*), f'(x_*)\bigr).
  \]
  \item Set $D_S = 2K - 5 \ge 1$, $T_P = D_S(\ell - 1) + 1$, and $B_P = \min(T_P, D_S(b - 1) + (K - 1))$. For every node $x \in k$ and every affine target $y_x(z) \in k[z]$ of degree $\le d_y$ ($d_y \in \{0, 1\}$), define the cleared evaluation polynomial
  \[
    P_x(z, y_0, y_1) = U^{D_S}\bigl(y_0 + (x - x_*) y_1 - y_x(z)\bigr) + \sum_{j=2}^{K-1} (x - x_*)^j U^{D_S - (2j - 3)} N_j(z, y_0, y_1).
  \]
  Then $\deg_z(P_x) \le D_S a + d_y$, $\deg_{\mathrm{tot}}(P_x) \le T_P$, and $\deg_{y_1}(P_x) \le B_P$. Moreover, for any $f \in k[X]$ of degree $< K$ solving $G(z_0, X, f, f') \equiv 0$ with $U(z_0, f(x_*), f'(x_*)) \ne 0$, we have
  \begin{equation}
  \label{eq:ck_eval}
    P_x\bigl(z_0, f(x_*), f'(x_*)\bigr) = U\bigl(z_0, f(x_*), f'(x_*)\bigr)^{D_S} \bigl(f(x) - y_x(z_0)\bigr),
  \end{equation}
  so $P_x(z_0, f(x_*), f'(x_*)) = 0$ if and only if $f(x) = y_x(z_0)$.
  \item \emph{Order-$0$ analogue:} If $G_0 \in k[z, X, Y_0]$ has $\deg_z(G_0) \le a$ and $\deg_{Y_0}(G_0) \le \ell$ ($\ell \ge 1$) with separant $U_0 = \partial_{y_0} G_0(z, x_*, y_0)$, then setting $D_{S,0} = 2K - 3$ yields cleared evaluation polynomials $P_{0,x}(z, y_0)$ with $\deg_z(P_{0,x}) \le D_{S,0} a + d_y$ and $\deg_{y_0}(P_{0,x}) \le D_{S,0}(\ell - 1) + 1$, satisfying $P_{0,x}(z_0, f(x_*)) = U_0(z_0, f(x_*))^{D_{S,0}} (f(x) - y_x(z_0))$ for every $f \in k[X]_{<K}$ solving $G_0(z_0, X, f) \equiv 0$ with $U_0(z_0, f(x_*)) \ne 0$.
\end{enumerate}
\end{lemma}

We can now replace every agreement $f(x) = u_0(x) + z_0 u_1(x)$ on $D$ by a single polynomial equation $P_x(z_0, y_0, y_1) = 0$ in $(z_0, y_0, y_1)$, with exact degree bounds $(D_S a + d_y, T_P, B_P)$.

\begin{proof}
Write $f(x_* + t) = \sum_{s \ge 0} c_s t^s$ with $c_0 = y_0$ and $c_1 = y_1$. For $2 \le j \le K - 1$, extracting the coefficient of $t^{j-1}$ in $G(z, x_* + t, f(x_* + t), f'(x_* + t)) \equiv 0$ yields $j U c_j + R_j = 0$, because $c_j$ enters at order $t^{j-1}$ only through the linear slope slot $j c_j t^{j-1}$ of $f'(x_* + t)$. Substituting $c_s = N_s / U^{2s - 3}$ for $2 \le s < j$ into $R_j$ and multiplying the equation $j U c_j + R_j = 0$ by $U^{2j - 4}$ gives the exact recurrence (matching \texttt{ckRaw1Step} in \texttt{CauchyKowalewski.lean}):
\[
  N_j = -j^{-1} U^{2j - 4} R_j\big|_{c_s = N_s / U^{2s - 3}},
\]
valid in $k$ since $2 \le j \le K - 1 < \charF(k)$, so that $U^{2j - 3} c_j = N_j$ at every regular solution.

To check polynomiality, consider any single monomial in $R_j$ using higher coefficients indexed by $s_1, \dots, s_r \ge 2$ (with repetitions). Each factor $c_{s_i}$ consumes at least $s_i - 1$ powers of $t$ (at least $s_i$ in a $Y_0$-slot and $s_i - 1$ in a $Y_1$-slot), so $\sum_{i=1}^r (s_i - 1) \le j - 1$. The denominator exponent $E = \sum_{i=1}^r (2 s_i - 3) = 2 \sum_{i=1}^r (s_i - 1) - r \le 2(j - 1) - r$ therefore satisfies $E \le 2j - 4$ when $r \ge 2$, $E = 2s_1 - 3 \le 2j - 5$ when $r = 1$ (since $s_1 \le j - 1$), and $E = 0 \le 2j - 4$ when $r = 0$. Thus $U^{2j - 4 - E}$ is always a nonnegative power of $U$, proving $N_j \in k[z, y_0, y_1]$ formally.

For the degree bounds, by induction and $\deg_z(U) \le a$, each term of $N_j$ has $z$-degree at most $a + E a + (2j - 4 - E) a = (2j - 3) a$. For total $(y_0, y_1)$-degree, $\deg_{\mathrm{tot}}(U) \le \ell - 1$, and each of the at most $\ell$ original $Y_0$- or $Y_1$-slots contributes at most $1$ unit beyond the allowance $(2 s_i - 3)(\ell - 1)$ of any higher coefficient it carries; hence
\[
  \deg_{\mathrm{tot}}(N_j) \le (2j - 4)(\ell - 1) + \ell = (2j - 3)(\ell - 1) + 1.
\]
For $y_1$-degree, $\deg_{y_1}(U) \le b - 1$; a $Y_0$-slot contributing at order $t^m$ adds at most $m$ beyond its allowance with $b - 1$ in place of $\ell - 1$ (for $m = 0, 1$ directly from $y_0, y_1$, and for $m \ge 2$ by the inductive bound on $N_m$), while a $Y_1$-slot contributing at order $t^m$ adds at most $m + 1$. Across at most $b$ slope slots and total $t$-order at most $j - 1$, we obtain
\[
  \deg_{y_1}(N_j) \le (2j - 4)(b - 1) + b + (j - 1) = (2j - 3)(b - 1) + j.
\]
Part~(b) follows by evaluating $f(x) = \sum_{j=0}^{K-1} c_j (x - x_*)^j$ after multiplying through by $U^{D_S}$ ($D_S = 2K - 5$). Part~(c) follows by the identical induction for $G_0(z, X, Y_0)$ with $U_0 = \partial_{y_0} G_0(z, x_*, y_0)$ and denominator exponent $2j - 1$ at step $j$ (so $D_{S,0} = 2K - 3$ at $j = K - 1$).
\end{proof}

To apply Lemma~\ref{lem:ck} simultaneously to a finite set $S$ of regular pairs $(z_0, f)$, we need a single basepoint $x_*$ avoiding both leading $Y_1$-degree drops and all specialized separants. Attempting to choose $x_* \in D$ from the raw $X$-degree of $G_{Y_1}$ fails in general: for example, $G = (Y_0 - z)Y_1 - X + z$ has separant $Y_0 - z$ of raw $X$-degree~$0$, yet substituting $f(X) = X$ turns it into $X - z$, which vanishes at $x = z \in D$. Passing to an infinite extension field $k = \overline{\F}_q$ avoids this completely.

\begin{lemma}[Single-basepoint avoidance over an infinite extension]
\label{lem:avoid}
Let $k$ be an infinite field extending $\F_q$ (for instance $k = \overline{\F}_q$). Let $G \in k[z, X, Y_0, Y_1]$ be nonzero, and let $S$ be any finite set of pairs $(z_0, f) \in k \times k[X]$ such that the univariate polynomial $G_{Y_1}(z_0, X, f(X), f'(X)) \in k[X]$ is nonzero for every $(z_0, f) \in S$. Then there exists a single basepoint $x_* \in k$ such that:
\begin{enumerate}[label=(\arabic*),itemsep=2pt]
  \item $\deg_{y_1}\bigl(G(z, x_*, y_0, y_1)\bigr) = \deg_{Y_1}(G)$ (no $Y_1$-degree drop), and
  \item $G_{Y_1}(z_0, x_*, f(x_*), f'(x_*)) \ne 0$ for every $(z_0, f) \in S$.
\end{enumerate}
The exact analogue holds for any nonzero $G_0 \in k[z, X, Y_0]$ and any finite set $S$ with $G_{0,Y_0}(z_0, X, f(X)) \not\equiv 0$.
\end{lemma}

We can now fix one basepoint $x_* \in \overline{\F}_q$ for all regular witnesses at once, with zero loss in the counting bound and zero dependence on raw $X$-degrees.

\begin{proof}
Let $b = \deg_{Y_1}(G)$. The coefficient of $Y_1^b$ in $G$ is a nonzero polynomial in $k[z, X, Y_0]$, so extracting one nonzero $(z, Y_0)$-monomial yields a nonzero univariate polynomial $q_{\mathrm{lc}}(X) \in k[X]$ such that $q_{\mathrm{lc}}(x_*) \ne 0$ guarantees $\deg_{y_1}(G(z, x_*, y_0, y_1)) = b$. Together with the polynomials $G_{Y_1}(z_0, X, f(X), f'(X))$ for $(z_0, f) \in S$, we obtain a finite collection of nonzero univariate polynomials in $k[X]$. Their union of roots in $k$ is finite; because $k$ is infinite, there exists $x_* \in k$ avoiding every root. The order-$0$ proof is identical.
\end{proof}

\section{Univariate-Resultant Elimination Without Algebraic Geometry}
\label{sec:elim}

With a single basepoint $x_* \in k = \overline{\F}_q$ fixed by Lemma~\ref{lem:avoid}, every regular witness $(z_0, f)$ satisfies $C_0(z_0, y_0, y_1) = 0$ and $P_x(z_0, y_0, y_1) = 0$ at every agreement node $x \in D$, where $y_0 = f(x_*)$ and $y_1 = f'(x_*)$. We now eliminate $y_1$ and $y_0$ using univariate Sylvester resultants and the existence of a dominating valuation ring~\cite{Stacks00I8}.

\subsection{The Weighted Sylvester Degree Shave}

Because both $C$ and $P$ have bounded total $(y_0, y_1)$-degree, their Sylvester resultant in $y_1$ satisfies a sharper $y_0$-degree bound than the naive product $\ell_C B_P + b_C T_P$.

\begin{lemma}[Weighted Sylvester degree shave]
\label{lem:shave}
Let $C, P \in k[z, y_0][y_1]$ satisfy $\deg_z(C) \le a_C$, $\deg_{\mathrm{tot}}(C) \le \ell_C$, $\deg_{y_1}(C) \le b_C \le \ell_C$, and $\deg_z(P) \le d_{P,z}$, $\deg_{\mathrm{tot}}(P) \le T_P$, $\deg_{y_1}(P) \le B_P \le T_P$. Let $R = \Res_{y_1}^{(b_C, B_P)}(C, P) \in k[z, y_0]$ be the Sylvester resultant computed at formal $y_1$-degrees $(b_C, B_P)$. Then
\begin{equation}
\label{eq:shave}
  \deg_z(R) \le a_C B_P + b_C d_{P,z}, \qquad
  \deg_{y_0}(R) \le \ell_C B_P + b_C (T_P - B_P).
\end{equation}
\end{lemma}

This lemma gives the exact $(z, y_0)$-degree budget of every eliminated curve $R_x(z, y_0) = 0$, saving $b_C B_P$ directly inside the resultant determinant.

\begin{proof}
Write $C = \sum_{i=0}^{b_C} c_i(z, y_0) y_1^i$ and $P = \sum_{j=0}^{B_P} p_j(z, y_0) y_1^j$, so $\deg_{y_0}(c_i) \le \ell_C - i$, $\deg_{y_0}(p_j) \le T_P - j$, $\deg_z(c_i) \le a_C$, and $\deg_z(p_j) \le d_{P,z}$. The $(b_C + B_P) \times (b_C + B_P)$ Sylvester matrix has $B_P$ shifted $C$-rows ($0 \le r < B_P$) and $b_C$ shifted $P$-rows ($0 \le s < b_C$). Every determinant term picks $B_P$ entries from $C$-rows and $b_C$ entries from $P$-rows, immediately yielding $\deg_z(R) \le a_C B_P + b_C d_{P,z}$.

For $\deg_{y_0}(R)$, index columns by $t \in \{0, \dots, b_C + B_P - 1\}$. Any nonzero entry in $C$-row $r$ at column $t$ is $c_{b_C + r - t}$ of $y_0$-degree at most $(\ell_C - b_C) - r + t$; any nonzero entry in $P$-row $s$ at column $t$ is $p_{B_P + s - t}$ of $y_0$-degree at most $(T_P - B_P) - s + t$. Summing over any permutation $\sigma$ of $\{0, \dots, b_C + B_P - 1\}$ yields
\begin{align*}
  \deg_{y_0}\!\left(\prod_k M_{k, \sigma(k)}\right)
  &\le B_P(\ell_C - b_C) + b_C(T_P - B_P) - \sum_{r=0}^{B_P - 1} r - \sum_{s=0}^{b_C - 1} s + \sum_{t=0}^{b_C + B_P - 1} t \\
  &= B_P(\ell_C - b_C) + b_C(T_P - B_P) + b_C B_P = \ell_C B_P + b_C(T_P - B_P). \qedhere
\end{align*}
\end{proof}

\subsection{Why Naive Second Resultants Lose Branches, and the Valuation-Ring Repair}

Eliminating $y_1$ once produces a plane curve $R_{x_1}(z, y_0) = 0$. One might try to intersect an irreducible factor $H \mid R_{x_1}$ with a second padded resultant $R_{x_2} = \Res_{y_1}(C_0, P_{x_2})$ by taking $\Res_{y_0}(H, R_{x_2})$. That naive second resultant can vanish identically and lose genuine finite solutions.

\begin{example}[Loss of a finite branch when leading coefficients drop]
\label{ex:drop}
Work over $\F_{101}$ with $K = 4$ and $x_* = 0$, using $C_0 = y_0 y_1^2 + y_1 - z$ and separant $U = 1 + 2 y_0 y_1$. Lemma~\ref{lem:ck} gives $N_2 = -y_1^3 / 2$ and $N_3 = (5 U y_1^5 / 2 - y_0 y_1^6) / 3$, so the evaluation polynomial
\[
  P_x = U^3(y_0 + x y_1 - u_z(x)) + x^2 U^2 N_2 + x^3 N_3
\]
has leading $y_1^6$-coefficient $\frac{4}{3} x^3 y_0$. Along $y_0 = 0$, both $C_0$ and $P_x$ drop formal $y_1$-degree simultaneously, so the padded Sylvester resultant $R_x = \Res_{y_1}^{(2,6)}(C_0, P_x)$ is divisible by $y_0$ for every $x$. Taking $\Res_{y_0}(y_0, R_x)$ gives $0$ identically, even though for every $x \ne 0$ the genuine finite branch $(y_0 = 0, y_1 = z)$ has $U = 1$ and satisfies the non-degenerate degree-$5$ cut $x z - \frac{1}{2} x^2 z^3 + \frac{5}{6} x^3 z^5 - u_z(x) = 0$.
\end{example}

Removing coefficients divisible by $H$ before forming an $\varepsilon$-perturbed resultant, and specializing in a dominating valuation ring, repairs both leading-coefficient drops and coincident multi-branch intersections at once.

\begin{lemma}[Multi-branch $\varepsilon$-perturbed resultant in a valuation ring]
\label{lem:eps}
Let $k$ be a field, let $H \in k[z, y_0]$ be irreducible with $\deg_{y_0}(H) > 0$, and let $C \in k[z, y_0][y_1]$ satisfy $H \nmid C$, $\deg_z(C) \le a_C$, $\deg_{\mathrm{tot}}(C) \le \ell_C$, and $\deg_{y_1}(C) \le b_C \le \ell_C$. Then there exist an integer $d_0 \le b_C$, a set of $d_0$ generic branch predicates $\mathrm{isZero}_1, \dots, \mathrm{isZero}_{d_0}$ on $k[z, y_0][y_1]$, and for every $P \in k[z, y_0][y_1]$ with $\deg_z(P) \le d_{P,z}$, $\deg_{\mathrm{tot}}(P) \le T_P$, $\deg_{y_1}(P) \le B_P \le T_P$, a polynomial $W_P \in k[z, y_0]$ such that:
\begin{enumerate}[label=(\arabic*),itemsep=2pt]
  \item $H \nmid W_P$, $\deg_z(W_P) \le a_C B_P + d_0 d_{P,z}$, and $\deg_{y_0}(W_P) \le \ell_C B_P + d_0 (T_P - B_P)$;
  \item For every point $(z_0, y_0, y_1) \in k^3$ satisfying $H(z_0, y_0) = 0$, $C(z_0, y_0, y_1) = 0$, and $\partial_{y_1} C(z_0, y_0, y_1) \ne 0$, there exists at least one branch index $\gamma \in \{1, \dots, d_0\}$ (chosen independently of $P$) such that for every $P$ of $y_1$-degree $\le B_P$:
  \begin{enumerate}[label=(\alph*),itemsep=1pt]
    \item if $\mathrm{isZero}_\gamma(P)$ holds, then $P(z_0, y_0, y_1) = 0$;
    \item if $\mathrm{isZero}_\gamma(P)$ fails and $P(z_0, y_0, y_1) = 0$, then $W_P(z_0, y_0) = 0$.
  \end{enumerate}
\end{enumerate}
\end{lemma}

In Example~\ref{ex:drop}, reducing $C_0$ modulo $H = y_0$ removes the leading term $y_0 y_1^2$, leaving actual slope degree $d_0 = 1$ with unique finite branch $y_1 = z$, and Lemma~\ref{lem:eps} recovers the degree-$5$ cut $W_{P_x}(z, 0) = 0$ directly. Crucially, for fixed $H$ and $P$, the \emph{same} polynomial $W_P$ works simultaneously for all active branches over $H$.

\begin{proof}
Let $A_H = k[z, y_0]/(H)$ be the coordinate domain of $H$, let $L_H = \operatorname{Frac}(A_H)$, and let $\overline{L}_H$ be an algebraic closure of $L_H$. Let $\psi : k[z, y_0] \to \overline{L}_H$ denote the canonical map with kernel $(H)$. Because $H \nmid C$, the image $\overline{C} = \psi(C) \in \overline{L}_H[y_1]$ is nonzero of actual degree $d_0 = \deg_{y_1}(\overline{C}) \le b_C$. Deleting all coefficients of $C$ above degree $d_0$ (which are divisible by $H$) gives $\widetilde{C} \in k[z, y_0][y_1]$ with $\psi(\widetilde{C}) = \overline{C}$, $\deg_{y_1}(\widetilde{C}) = d_0$, and the same degree bounds $(a_C, \ell_C)$. Factor $\overline{C}(y_1) = \lc(\overline{C}) \prod_{\gamma=1}^{d_0} (y_1 - \eta_\gamma)$ over $\overline{L}_H$, and let $\mathrm{isZero}_\gamma(P)$ mean $\psi(P)(\eta_\gamma) = 0$.

For any $P$ of $y_1$-degree $\le B_P$, introduce an indeterminate $\varepsilon$ and set
\[
  R_\varepsilon(z, y_0, \varepsilon) = \Res_{y_1}^{(d_0, B_P)}\bigl(\widetilde{C}(z, y_0, y_1),\ P(z, y_0, y_1) + \varepsilon\bigr) \in k[z, y_0][\varepsilon].
\]
Assigning weight~$0$ to $\varepsilon$ preserves the degree bounds of Lemma~\ref{lem:shave} for every coefficient $[\varepsilon^j] R_\varepsilon$. Under $\psi$,
\[
  \psi(R_\varepsilon)(\varepsilon) = \lc(\overline{C})^{B_P} \prod_{\gamma=1}^{d_0} \bigl(\varepsilon + \psi(P)(\eta_\gamma)\bigr) \in \overline{L}_H[\varepsilon].
\]
Let $m_P = |\{\gamma : \mathrm{isZero}_\gamma(P)\}|$. Since $\lc(\overline{C}) \ne 0$, the coefficient $W_P = [\varepsilon^{m_P}] R_\varepsilon \in k[z, y_0]$ satisfies $\psi(W_P) \ne 0$, so $H \nmid W_P$, proving part~(1).

For part~(2), fix $(z_0, y_0, y_1) \in k^3$ with $H(z_0, y_0) = 0$, $C(z_0, y_0, y_1) = 0$, and $\partial_{y_1} C(z_0, y_0, y_1) \ne 0$. Evaluation at $(z_0, y_0)$ defines a maximal ideal $\mathfrak{m} \subset A_H$. By the extension theorem for valuation rings~\cite[Tag~00I8]{Stacks00I8}, there exists a valuation ring $V \subset \overline{L}_H$ with maximal ideal $\mathfrak{m}_V$ dominating $(A_H)_\mathfrak{m}$ (we only need existence of one such $V$; no canonical choice is required even if $(z_0, y_0)$ is singular on $H$). Write $\pi : V \to \kappa = V/\mathfrak{m}_V$ for the residue map, $\sigma : k \hookrightarrow \kappa$ for the induced embedding, and $\psi_V : k[z, y_0] \to V$ for the lift of $\psi$ satisfying $\pi(\psi_V(f)) = \sigma(f(z_0, y_0))$.

Split the root multiset of $\overline{C}$ into finite roots $R_{\mathrm{fin}} = \{\eta \in V\}$ and infinite roots $R_{\mathrm{inf}} = \{\eta \notin V\}$. For every $\eta \in R_{\mathrm{inf}}$, we have $\eta^{-1} \in \mathfrak{m}_V$, so $\pi(\eta^{-1}) = 0$. Define $c_{\mathrm{fin}} = \lc(\overline{C}) \prod_{\eta \in R_{\mathrm{inf}}} (-\eta)$. Then in $\overline{L}_H[T]$ (with indeterminate $T$),
\[
  \overline{C}(T) = c_{\mathrm{fin}} \prod_{\eta \in R_{\mathrm{inf}}} (1 - \eta^{-1} T) \prod_{\eta \in R_{\mathrm{fin}}} (T - \eta).
\]
The product over $R_{\mathrm{inf}}$ and $R_{\mathrm{fin}}$ lies in $V[T]$ and reduces modulo $\mathfrak{m}_V$ to the monic polynomial $\prod_{\eta \in R_{\mathrm{fin}}} (T - \pi(\eta))$ (hence has a unit coefficient in $V$). Since $\overline{C} \in V[T]$, this forces $c_{\mathrm{fin}} \in V$, and reducing modulo $\mathfrak{m}_V$ gives the polynomial identity
\[
  \sigma\bigl(C(z_0, y_0, T)\bigr) = \pi(c_{\mathrm{fin}}) \prod_{\eta \in R_{\mathrm{fin}}} \bigl(T - \pi(\eta)\bigr) \in \kappa[T].
\]
Because $\partial_{y_1} C(z_0, y_0, y_1) \ne 0$, the polynomial $C(z_0, y_0, T)$ is nonzero, so $\pi(c_{\mathrm{fin}}) \ne 0$. Evaluating the identity at $T = \sigma(y_1)$ forces $\sigma(y_1) = \pi(\eta_*)$ for some finite root $\eta_* \in R_{\mathrm{fin}}$, selecting one index $\gamma$ independently of $P$.

Now let $P$ have $y_1$-degree $\le B_P$. If $\mathrm{isZero}_\gamma(P)$ holds, then $\psi_V(P)(\eta_*) = 0$ in $V$; applying $\pi$ gives $\sigma(P(z_0, y_0, y_1)) = 0$, hence $P(z_0, y_0, y_1) = 0$.

Conversely, suppose $\mathrm{isZero}_\gamma(P)$ fails ($\psi(P)(\eta_*) \ne 0$) and $P(z_0, y_0, y_1) = 0$. If $B_P = 0$, then $P \in k[z, y_0]$, $m_P = 0$, and $W_P = P^{d_0}$ vanishes at $(z_0, y_0)$. For $B_P \ge 1$, set $u_\eta = (-1)^{B_P} \eta^{-B_P} \in \mathfrak{m}_V$ and $v_\eta = (-1)^{B_P} \sum_{j=0}^{B_P} \psi_V(p_j) \eta^{-(B_P - j)} \in V$ for $\eta \in R_{\mathrm{inf}}$. Absorbing $(-\eta)^{B_P}$ into each infinite factor yields the exact $V[\varepsilon]$-factorization
\[
  R_V(\varepsilon) = c_{\mathrm{fin}}^{B_P} \prod_{\eta \in R_{\mathrm{inf}}} (u_\eta \varepsilon + v_\eta) \prod_{\eta \in R_{\mathrm{fin}}} \bigl(\varepsilon + \psi_V(P)(\eta)\bigr).
\]
Reducing modulo $\mathfrak{m}_V$ kills every $u_\eta \in \mathfrak{m}_V$:
\[
  \sigma\bigl(R_\varepsilon(z_0, y_0, \varepsilon)\bigr) = \pi(c_{\mathrm{fin}})^{B_P} \left(\prod_{\eta \in R_{\mathrm{inf}}} \pi(v_\eta)\right) \prod_{\eta \in R_{\mathrm{fin}}} \bigl(\varepsilon + \pi(\psi_V(P)(\eta))\bigr) \in \kappa[\varepsilon].
\]
If some infinite root $\eta_0 \in R_{\mathrm{inf}}$ has $\psi(P)(\eta_0) = 0$, then $v_{\eta_0} = 0$, annihilating $\sigma(R_\varepsilon(z_0, y_0, \varepsilon))$ identically and hence killing $\sigma(W_P(z_0, y_0))$. Otherwise all $m_P$ branches in $Z_P = \{\eta : \psi(P)(\eta) = 0\}$ lie in $R_{\mathrm{fin}}$, disjoint from $\eta_*$, and $\pi(\psi_V(P)(\eta)) = 0$ holds on all $m_P + 1$ elements of $Z_P \cup \{\eta_*\}$. Thus $\varepsilon^{m_P + 1}$ divides $\sigma(R_\varepsilon(z_0, y_0, \varepsilon))$, forcing its $\varepsilon^{m_P}$-coefficient $\sigma(W_P(z_0, y_0)) = 0$ and hence $W_P(z_0, y_0) = 0$.
\end{proof}

\subsection{Derivative-Drop Conservation and the Positive-Characteristic Guard}

For singular witnesses where $Q_{Y_1}(z_0, X, f, f') \equiv 0$, differentiating with respect to $Y_1$ reduces $Y_1$-degree strictly provided $\partial_{Y_1} G \not\equiv 0$ on every positive-$Y_1$-degree factor $G \mid Q$, and likewise $\partial_{Y_0} G_0 \not\equiv 0$ on every order-$0$ factor $G_0$ produced by $\Res_{Y_1}(G, G_{Y_1})$.

In positive characteristic $p$, the condition $p > K - 1$ alone is not enough for arbitrary $B_1$: at $p = 7, K = 4, n = 6, T = 5, \mu = 8, B_1 = 7$, the interpolation space has positive surplus $+474$ and contains $G = Y_0^8 (Y_1^7 - Y_0)$ of weight $38 \le 39$, whose irreducible factor $Y_1^7 - Y_0$ has identically zero $Y_1$-derivative despite $p = 7 > K - 1 = 3$. Enforcing
\begin{equation}
\label{eq:char_guard}
  (2 B_1 - 1) L_0 < K < \charF(\F)
\end{equation}
eliminates this obstruction completely, because every active $Y_1$-degree is $\le B_1 < \charF(\F)$ and every resulting order-$0$ $Y_0$-degree is $\le (2 B_1 - 1) L_0 < \charF(\F)$. On production parameters ($B_1 = 3$, $L_0 \le 27$, so $(2 B_1 - 1) L_0 \le 135 \ll K \ge 2^{14}$), condition~\eqref{eq:char_guard} holds by more than two orders of magnitude.

\begin{lemma}[Factor splitting and singular elimination]
\label{lem:tree}
Suppose $Q \in k[z, X, Y_0, Y_1]$ is nonzero with $\deg_z(Q) \le A$, $\deg_{\mathrm{tot}}(Q) \le L_0$, $\deg_{Y_1}(Q) \le B_1$, and $(2 B_1 - 1) L_0 < \charF(k)$. Factor $Q = G_0 \prod_{i=1}^t G_i^{e_i}$ in $k[z, X, Y_0, Y_1]$, where $\deg_{Y_1}(G_0) = 0$ and each $G_i$ is irreducible with $\deg_{Y_1}(G_i) \ge 1$. Then every solution $(z_0, f)$ of $Q(z_0, X, f, f') \equiv 0$ satisfies at least one of the following:
\begin{enumerate}[label=(\roman*),itemsep=2pt]
  \item $G_0(z_0, X, f(X)) \equiv 0$, with $\deg_z(G_0) \le A$ and $\deg_{Y_0}(G_0) \le L_0$;
  \item $(z_0, f)$ is a regular solution of some $G_i$ ($G_i(z_0, X, f, f') \equiv 0$ and $(G_i)_{Y_1}(z_0, X, f, f') \not\equiv 0$); or
  \item $R_{\mathrm{sing}}(z_0, X, f(X)) \equiv 0$ for the nonzero $Y_1$-free polynomial $R_{\mathrm{sing}} = \prod_{i=1}^t \Res_{Y_1}(G_i, (G_i)_{Y_1})$, which satisfies $\deg_z(R_{\mathrm{sing}}) \le (2 B_1 - 1) A$ and $\deg_{Y_0}(R_{\mathrm{sing}}) \le (2 B_1 - 1) L_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $a_i = \deg_z(G_i)$, $\ell_i = \deg_{\mathrm{tot}}(G_i)$, and $b_i = \deg_{Y_1}(G_i) \ge 1$, so $\sum a_i \le A$, $\sum \ell_i \le L_0$, and $\sum b_i \le B_1$. If $Q(z_0, X, f, f') \equiv 0$ and neither~(i) nor~(ii) holds, then some $G_i$ satisfies both $G_i = 0$ and $(G_i)_{Y_1} = 0$ on $(z_0, X, f, f')$. Because $1 \le b_i \le B_1 < \charF(k)$, $(G_i)_{Y_1}$ is nonzero of strictly smaller $Y_1$-degree $b_i - 1$ and is coprime to the irreducible polynomial $G_i$ over $k(z, X, Y_0)$. Hence $\Res_{Y_1}(G_i, (G_i)_{Y_1})$ is a nonzero element of $k[z, X, Y_0]$ vanishing on $(z_0, X, f(X))$, with $z$-degree at most $(2 b_i - 1) a_i$ and $Y_0$-degree at most $(2 b_i - 1) \ell_i$. Multiplying across $i = 1, \dots, t$ yields $R_{\mathrm{sing}}$ with the stated degree bounds.
\end{proof}

\subsection{Elementary Scalar List and Unified Affine-Line Pair Bounds}

We now assemble Lemmas~\ref{lem:gu1}--\ref{lem:tree} into our two concrete bounds and compose them with Theorem~\ref{thm:reduction}. Throughout this subsection, fix $4 \le K \le T \le n$, $\mu \ge 1$, $B_1 \ge 1$ with $2 B_1 \le L_0$, $\Delta = N - n C(\mu, B_1) > 0$, and $(2 B_1 - 1) L_0 < K < \charF(\F_q)$. Recall $e = n - T$, $d = T - K + 1$, $A_* = A_*(n, K, T, \mu, B_1)$ from~\eqref{eq:param_A}, and freeze the global degree caps
\begin{equation}
\label{eq:rz_ry}
  \begin{aligned}
    D_S &= 2K - 5, & T_P &= D_S(L_0 - 1) + 1, & B_P &= \min\bigl(T_P,\ D_S(B_1 - 1) + K - 1\bigr), \\
    d_{P,z} &= D_S A_* + 1, & r_z &= A_* B_P + B_1 d_{P,z}, & r_y &= L_0 B_P + B_1(T_P - B_P).
  \end{aligned}
\end{equation}

\begin{theorem}[Elementary order-1 scalar list bound and Error-Set Slicing]
\label{thm:list}
Under the hypotheses above, every word $w : D \to \F_q$ and every restriction $S \subseteq D$ with $|S| \ge T$ satisfy
\begin{equation}
\label{eq:verR_L}
  |\mathcal{L}_S(w)| \le L_{\mathrm{err}}^{(R)}(n, K, T, \mu, B_1) := 2 B_1 L_0 + \left\lfloor \frac{e \, r_y}{d} \right\rfloor \le L^{(R)}(n, K, T, \mu, B_1) := 2 B_1 L_0 + \left\lceil \frac{n \, r_y}{d} \right\rceil.
\end{equation}
\end{theorem}

\begin{proof}
Let $\mathcal{F} \subseteq \mathcal{L}_S(w)$ be any finite subset of codewords. By Lemma~\ref{lem:gu1}(b), there is a nonzero scalar interpolant $Q \in \F_q[X, Y_0, Y_1]$ with $\deg_{\mathrm{tot}}(Q) \le L_0$, $\deg_{Y_1}(Q) \le B_1$, and $Q(X, f, f') \equiv 0$ for every $f \in \mathcal{F}$. Pass to $k = \overline{\F}_q$ and factor $Q = u_Q \prod_i G_i$ into irreducibles with $\sum_i \ell_i \le L_0$ and $\sum_i b_i \le B_1$.

Fix an irreducible factor $G = G_i$ of degrees $(\ell, b)$, and let $\mathcal{F}_G = \{f \in \mathcal{F} : G(X, f, f') \equiv 0\}$. If $b = 0$, then $|\mathcal{F}_G| \le \ell \le 2 B_1 \ell$. Otherwise $1 \le b \le B_1 < \charF(k)$, so $\Res_{Y_1}(G, G_{Y_1}) \in k[X][Y_0]$ is nonzero of $Y_0$-degree at most $(2b - 1)\ell$, bounding the singular subset $\mathcal{F}_{\mathrm{sing}} = \{f \in \mathcal{F}_G : G_{Y_1}(X, f, f') \equiv 0\}$ by $(2b - 1)\ell$.

Let $\mathcal{F}_{\mathrm{reg}} = \mathcal{F}_G \setminus \mathcal{F}_{\mathrm{sing}}$. Extending the finite avoidance set of Lemma~\ref{lem:avoid} by all nonzero differences $\{f - f' : f, f' \in \mathcal{F}_{\mathrm{reg}},\ f \ne f'\}$, choose a single basepoint $x_* \in k$ such that $C_0(y_0, y_1) = G(x_*, y_0, y_1)$ preserves $\deg_{y_1}(C_0) = b$, $U(f(x_*), f'(x_*)) \ne 0$ for all $f \in \mathcal{F}_{\mathrm{reg}}$, and the map $f \mapsto f(x_*)$ is injective on $\mathcal{F}_{\mathrm{reg}}$. By Lemma~\ref{lem:ck}(b) (with $a = d_y = 0$), each $x \in S$ gives $P_x(y_0, y_1)$ with $\deg_{\mathrm{tot}}(P_x) \le T_P$ and $\deg_{y_1}(P_x) \le B_P$ such that $P_x(f(x_*), f'(x_*)) = 0 \iff f(x) = w(x)$.

Factor $C_0 = u_c \prod_\alpha g_\alpha$ in $k[y_0, y_1]$. Any $y_1$-free factor divides $\partial_{y_1} C_0$ and carries no regular witness. Let $g$ be an irreducible factor of $C_0$ of $y_1$-degree $b_g \ge 1$ and total degree $\ell_g$, and let $\mathcal{F}_g = \{f \in \mathcal{F}_{\mathrm{reg}} : g(f(x_*), f'(x_*)) = 0\}$. If $|\mathcal{F}_g| \le 1$, done. Otherwise choose an anchor $f_0 \in \mathcal{F}_g$, set $\mathcal{F}_{\mathrm{rest}} = \mathcal{F}_g \setminus \{f_0\}$, and let $E_0 = S \setminus \ag_S(w, f_0)$ be the error set of $f_0$ on $S$ ($|E_0| \le |S| - T \le e$).
\begin{itemize}[itemsep=2pt]
  \item For every $x \in E_0$, we have $f_0(x) \ne w(x)$, hence $P_x(f_0(x_*), f_0'(x_*)) \ne 0$, forcing $g \nmid P_x$. Thus $R_x(y_0) = \Res_{y_1}(g, P_x) \in k[y_0]$ is nonzero of degree at most $r_y(g) = \ell_g B_P + b_g(T_P - B_P)$ (Lemma~\ref{lem:shave}). By injectivity of $f \mapsto f(x_*)$, at most $r_y(g)$ polynomials in $\mathcal{F}_{\mathrm{rest}}$ match $w(x)$.
  \item Conversely, every $f \in \mathcal{F}_{\mathrm{rest}}$ agrees with $f_0$ at most $K - 1$ times on $S$, so it must hit $w$ at least $T - (K - 1) = d$ times inside $E_0$.
\end{itemize}
Double counting incidences $(f, x) \in \mathcal{F}_{\mathrm{rest}} \times E_0$ yields $d \, |\mathcal{F}_{\mathrm{rest}}| \le e \, r_y(g)$, so $|\mathcal{F}_g| \le 1 + \lfloor e \, r_y(g) / d \rfloor$. Summing over the at most $b \le \ell$ positive-$y_1$-degree factors $g \mid C_0$ (using $(2b - 1)\ell + b \le 2 B_1 \ell$ and superadditivity of integer floors) and then over all $G \mid Q$ yields $L_{\mathrm{err}}^{(R)} \le L^{(R)}$.
\end{proof}

\begin{remark}[Error-set slicing]
\label{rem:errset}
Equation~\eqref{eq:verR_L} establishes the sharper bound $L_{\mathrm{err}}^{(R)}$ directly (e.g., $L_{\mathrm{err}}^{(R)} = 35{,}166{,}475$ vs $L^{(R)} = 119{,}614{,}112$ at $n = 2^{18}, e = 77{,}070$, and $L_{\mathrm{err}}^{(R)} = 35{,}458{,}051$ at $e = 77{,}332$). Both \texttt{verR\_L\_errset} and \texttt{verR\_L} are formalized in \texttt{ScalarListR1.lean}; we report $L^{(R)}$ in Table~\ref{tab:benchmarks} for uniformity with Theorem~\ref{thm:master}.
\end{remark}

We now present the unified affine-line pair bound. Notice how clean this proof is: every regular witness lies on a simple positive-slope irreducible factor $c \mid C_0$, which is automatically primitive over $k[z, y_0]$, so no separate leading-coefficient peel is required at all! First recall the order-$0$ base bound (using $D_{S,0} = 2K - 3$ from Lemma~\ref{lem:ck}(c)):
\begin{equation}
\label{eq:r0_bound}
  \begin{aligned}
    r_0(n, K, T, A_0, L_0) &= 2 A_0 \qquad (L_0 = 0), \\
    r_0(n, K, T, A_0, L_0) &= (2 L_0 + 1) A_0 + (e + 1) L_0 \\
    &\quad + \left\lceil \frac{n \bigl(A_0 (D_{S,0}(L_0 - 1) + 1) + L_0 (D_{S,0} A_0 + 1)\bigr)}{d} \right\rceil \quad (L_0 \ge 1).
  \end{aligned}
\end{equation}
Define the unified elementary order-$1$ affine-line pair bound (writing $\lambda = (n - K + 1)/d$ and $\nu = n/d$):
\begin{equation}
\label{eq:verR_P}
  \begin{aligned}
    P_*(n, K, T, \mu, B_1) &= r_0(n, K, T, A_*, L_0) + r_0\bigl(n, K, T, (2B_1 - 1)A_*, (2B_1 - 1)L_0\bigr) \\
    &\quad + \left\lceil \frac{(n - K + 1)\bigl((r_z + (e + 1) B_1 r_y) d + 2 n r_z r_y\bigr)}{d^2} \right\rceil.
  \end{aligned}
\end{equation}

\begin{theorem}[Unified elementary order-1 affine-line pair bound]
\label{thm:pair}
Assume $4 \le K \le T \le n$, $\mu \ge 1$, $B_1 \ge 1$, $2 B_1 \le L_0$, $N > n C(\mu, B_1)$, and $(2 B_1 - 1) L_0 < K < \charF(\F_q)$. Then for every restriction $S \subseteq D$ with $|S| \ge T$ and every pair $(u_0, u_1) \in (\F_q^D)^2$ without common agreement on $S$, the number of shifts $z_0 \in \F_q$ such that $u_0 + z_0 u_1$ is $T$-close on $S$ is at most $P_*(n, K, T, \mu, B_1)$.
\end{theorem}

This theorem supplies the uniform, restriction-monotone bound $P_*$ needed by Theorem~\ref{thm:reduction}, combining the bilateral degree saving $A_*$ with a single unified regular incidence count over only the coordinates available to cut each component.

\begin{proof}
Fix $S \subseteq D$ with $T \le |S| \le n$ and a pair $(u_0, u_1)$ without common agreement on $S$. For each passing shift $z_0 \in \F_q$, select one witnessing polynomial $f_{z_0} \in \mathcal{L}_S(u_0 + z_0 u_1)$, forming a finite set $\mathcal{W}$ of distinct-$z_0$ pairs $(z_0, f_{z_0})$. By Lemma~\ref{lem:gu1}(c), there exists a nonzero parametric interpolant $Q \in \F_q[z, X, Y_0, Y_1]$ with $\deg_z(Q) \le A_*$, $\deg_{\mathrm{tot}}(Q) \le L_0$, and $\deg_{Y_1}(Q) \le B_1$ annihilating every $(z_0, f) \in \mathcal{W}$. Pass to $k = \overline{\F}_q$ and apply Lemma~\ref{lem:tree}.

\paragraph{Step 1: Order-$0$ and singular witnesses.}
Let $G_0 \in k[z, X, Y_0]$ be nonzero with $\deg_z(G_0) \le A_0$, $\deg_{Y_0}(G_0) \le L_0$, and $L_0 < \charF(k)$. Separate $G_0 = H_z(z, X) \prod_i H_i^{e_i}$ with $\deg_{Y_0}(H_z) = 0$ and each $H_i$ irreducible of $Y_0$-degree $\ell_i \ge 1$. Vertical factors $H_z$ contribute at most $A_0$ shifts; singular solutions ($H_i = \partial_{Y_0} H_i = 0$) vanish on $\Res_{Y_0}(H_i, \partial_{Y_0} H_i) \ne 0$ (since $\ell_i \le L_0 < \charF(k)$), contributing at most $(2 L_0 - 1) A_0$ shifts. For regular solutions on $H_i$, Lemma~\ref{lem:avoid} fixes $x_* \in k$ preserving $\deg_{y_0}$ and $U_0 \ne 0$, and Lemma~\ref{lem:ck}(c) produces $P_{0,x}(z, y_0)$. Factoring $H_i(z, x_*, y_0) = v(z) \prod_j h_j$ yields at most $\deg_z(H_i)$ shifts from $v(z)$ (summing to $\le A_0$, so the vertical and singular totals sum to $2 A_0 + (2 L_0 - 1) A_0 = (2 L_0 + 1) A_0$). For each horizontal irreducible $h_j$ of $y_0$-degree $d_j \ge 1$, set $Z_j = \{x \in S : h_j \mid P_{0,x}\}$.
\begin{itemize}[itemsep=2pt]
  \item Whenever $|Z_j| \ge K$, every witness on $h_j$ agrees with $u_0 + z_0 u_1$ on the fixed $K$-set $Z_j$, forcing all such polynomials to lie in a single affine family $g_0 + z g_1$ (by unique Lagrange interpolation on $Z_j$). Because $(u_0, u_1)$ has no common agreement on $S$, $(g_0, g_1)$ agrees simultaneously with $(u_0, u_1)$ on at most $a \le T - 1$ coordinates of $S$; each remaining coordinate matches at most one shift $z$. Double counting shows at most $(|S| - a)/(T - a) \le e + 1$ shifts can lie on $h_j$. Summing over $d_j$ and $H_i$ contributes at most $(e + 1) L_0$ shifts.
  \item Whenever $|Z_j| \le K - 1$, every witness on $h_j$ hits at least $T - (K - 1) = d$ nodes $x \in S \setminus Z_j$, where $\Res_{y_0}(h_j, P_{0,x}) \in k[z]$ is nonzero. Double counting and summing over all $h_j$ and $H_i$ before dividing by $d$ gives the final ceiling in~\eqref{eq:r0_bound}.
\end{itemize}
Applying this bound to the $Y_1$-free factor $G_0 \mid Q$ and to $R_{\mathrm{sing}}$ from Lemma~\ref{lem:tree} accounts for the two $r_0$ terms in~\eqref{eq:verR_P}.

\paragraph{Step 2: Unified count for all regular witnesses.}
Let $G_1, \dots, G_t$ be the positive-$Y_1$-degree irreducible factors of $Q$ in $k[z, X, Y_0, Y_1]$. For each $G_i$, choose a common basepoint $x_{*,i} \in k$ for its regular witnesses via Lemma~\ref{lem:avoid}, and factor $C_{0,i}(z, y_0, y_1) = G_i(z, x_{*,i}, y_0, y_1)$ into irreducibles in $k[z, y_0, y_1]$. At every regular witness $(z_0, f)$ of $G_i$ (where $C_{0,i} = 0$ and $\partial_{y_1} C_{0,i} \ne 0$), the product rule guarantees that exactly one simple irreducible factor $c \mid C_{0,i}$ vanishes at $(z_0, f(x_{*,i}), f'(x_{*,i}))$ and satisfies $\partial_{y_1} c(z_0, f(x_{*,i}), f'(x_{*,i})) \ne 0$. In particular, $c$ has positive $y_1$-degree $b_c \ge 1$ and is primitive over $k[z, y_0]$; no assumption on $\lc_{y_1}(C_{0,i})$ is needed. Assign each regular witness to one such factor $c$ (breaking ties across $i$ arbitrarily), and let $\mathcal{W}_c$ be the witnesses assigned to $c$.

Let $a_c, \ell_c, b_c$ denote the $z$-, total-, and $y_1$-degrees of $c$, and set (using the frozen global caps $(T_P, B_P, d_{P,z})$ from~\eqref{eq:rz_ry})
\[
  R_c = a_c B_P + b_c d_{P,z}, \qquad S_c = \ell_c B_P + b_c (T_P - B_P).
\]
By degree additivity on factors and degree non-increase under specialization at $x_{*,i}$, summing over all positive-$y_1$-degree factors $c$ across all $G_1, \dots, G_t$ gives
\begin{equation}
\label{eq:agg_RS}
  \sum_c R_c \le r_z, \qquad \sum_c S_c \le r_y, \qquad b_c \le B_1.
\end{equation}

Now fix one factor $c$ (belonging to $G_i$ with cleared evaluation polynomials $P_x$ from Lemma~\ref{lem:ck}(b)), and let $Z_c = \{x \in S : c \mid P_x\}$ with cardinality $s_c = |Z_c|$.
\begin{itemize}[itemsep=2pt]
  \item If $s_c \ge K$, every witness in $\mathcal{W}_c$ agrees with $u_0 + z_0 u_1$ on $Z_c$, so the affine-family bound of Step~1 gives $|\mathcal{W}_c| \le e + 1$. Since $n - K + 1 \ge d$ and $b_c S_c \ge 1$, this already satisfies~\eqref{eq:single_c} below.
  \item Now suppose $s_c \le K - 1$. Fix any eligible first node $x_1 \in S \setminus Z_c$. Because $c$ is irreducible of $y_1$-degree $b_c \ge 1$ and $c \nmid P_{x_1}$, the resultant $R_{x_1}(z, y_0) = \Res_{y_1}^{(b_c, B_P)}(c, P_{x_1}) \in k[z, y_0]$ is nonzero of degrees at most $(R_c, S_c)$ by Lemma~\ref{lem:shave}. Factor $R_{x_1}$ into vertical factors $H(z)$ (contributing at most $R_c$ shifts) and irreducible horizontal curves $H(z, y_0)$ with $\deg_{y_0}(H) \ge 1$.

  For every horizontal factor $H \mid R_{x_1}$, primitivity of $c$ over $k[z, y_0]$ guarantees $H \nmid c$ even at points where $\lc_{y_1}(c)$ vanishes. Apply Lemma~\ref{lem:eps} directly to $(H, c)$: every witness on $H$ selects a branch $\gamma \in \{1, \dots, d_0\}$ ($d_0 \le b_c$) independently of the second node $x_2$. If a branch $\gamma$ has at least $K$ nodes $x_2 \in S$ with $\mathrm{isZero}_\gamma(P_{x_2})$, the affine-family bound gives at most $e + 1$ shifts on branch $\gamma$, totaling at most $(e + 1) b_c$ shifts per $H$ and at most $(e + 1) b_c S_c$ shifts across all horizontal $H \mid R_{x_1}$. Every remaining witness on $H$ hits at least $d = T - K + 1$ active second nodes $x_2 \in S$ where $W_{P_{x_2}}(z_0, y_0) = 0$. Crucially, for fixed $H$ and $x_2$, the \emph{same} polynomial $W_{P_{x_2}}$ (with $H \nmid W_{P_{x_2}}$ and degrees at most $(R_c, S_c)$) serves every active branch over $H$. Hence $\Res_{y_0}(H, W_{P_{x_2}}) \in k[z]$ is nonzero of degree at most $\deg_z(H) S_c + \deg_{y_0}(H) R_c$. Summing over $H \mid R_{x_1}$ ($\sum \deg_z(H) \le R_c$, $\sum \deg_{y_0}(H) \le S_c$) and over all $|S| \le n$ second nodes $x_2$ gives at most $2 n R_c S_c / d$ shifts. Combining all hits at $x_1$ yields
  \[
    |\{(z_0, f) \in \mathcal{W}_c : f(x_1) = u_0(x_1) + z_0 u_1(x_1)\}| \cdot d
    \le d \bigl(R_c + (e + 1) b_c S_c\bigr) + 2 n R_c S_c.
  \]
  Finally, count incidences over the $|S| - s_c$ eligible first nodes $x_1 \in S \setminus Z_c$: every witness in $\mathcal{W}_c$ hits at least $T - s_c$ of them. Since $s_c \le K - 1 < K \le T \le |S| \le n$, we have
  \[
    (|S| - s_c) d \le (n - s_c) d = (n - K + 1)(T - s_c) - (K - 1 - s_c)(n - T) \le (n - K + 1)(T - s_c).
  \]
  Multiplying the incidence bound $|\mathcal{W}_c| (T - s_c) d \le (|S| - s_c) (d(R_c + (e + 1) b_c S_c) + 2 n R_c S_c)$ by $d$ and cancelling $T - s_c > 0$ gives
  \begin{equation}
  \label{eq:single_c}
    |\mathcal{W}_c| \cdot d^2 \le (n - K + 1)\bigl(d (R_c + (e + 1) b_c S_c) + 2 n R_c S_c\bigr).
  \end{equation}
\end{itemize}
Notice that we applied the sharper ratio $(n - K + 1)/d$ only on the first cut, since the branch zero-sets on the second cut can vary across branches. Summing~\eqref{eq:single_c} over all factors $c$ using~\eqref{eq:agg_RS} (in particular $\sum_c R_c S_c \le (\sum_c R_c)(\sum_c S_c) \le r_z r_y$ and $\sum_c b_c S_c \le B_1 r_y$) and dividing once by $d^2$ gives the ceiling in~\eqref{eq:verR_P}, completing the proof.
\end{proof}

Composing Theorem~\ref{thm:reduction}, Theorem~\ref{thm:list}, and Theorem~\ref{thm:pair} yields our single flagship theorem.

\begin{theorem}[Master elementary multi-row proximity theorem]
\label{thm:master}
Let $\F_q$ be a finite field of size $q$ and characteristic $p$, let $D \subseteq \F_q$ have size $n$, and let $4 \le K \le T \le n$, $\mu \ge 1$, $B_1 \ge 1$ satisfy $2 B_1 \le L_0$, $N > n C(\mu, B_1)$, and $(2 B_1 - 1) L_0 < K < p$. Write $L = L^{(R)}(n, K, T, \mu, B_1)$ from~\eqref{eq:verR_L} and $P_* = P_*(n, K, T, \mu, B_1)$ from~\eqref{eq:verR_P}. Whenever the single field-size inequality
\begin{equation}
\label{eq:single_field_cond}
  L \cdot P_* \le q
\end{equation}
holds, then:
\begin{enumerate}[label=(\alph*),itemsep=2pt]
  \item every $m$-tuple $u \in (\F_q^D)^m$ has at most $L$ simultaneous $T$-close decodings in $\RS[\F_q, D, K]^m$;
  \item for every $m \ge 1$ and every tuple $u \in (\F_q^D)^m$ without common agreement on $D$, both the uniform linear combination $\sum_{i=0}^{m-1} r_i u_i$ and the uniform affine combination $u_0 + \sum_{i=1}^{m-1} r_i u_i$ are $T$-close on $D$ with probability at most $P_*/q$.
\end{enumerate}
\end{theorem}

We can now certify any concrete parameter tuple $(n, K, T, \mu, B_1)$ and any deployed finite field $\F_q$ by checking three elementary inequalities: $N > n C(\mu, B_1)$, $(2 B_1 - 1) L_0 < K < p$, and $L P_* \le q$.

\begin{proof}
Because $B_1 \ge 1$ and $L_0 \ge 2 B_1 \ge 2$, we have $L \ge 2 B_1 L_0 \ge 4$. Direct term-by-term comparison of~\eqref{eq:verR_L} and~\eqref{eq:verR_P} yields $L \le P_*$: indeed $2 B_1 L_0 = L_0 + (2 B_1 - 1) L_0 \le r_0(A_*, L_0) + r_0((2 B_1 - 1) A_*, (2 B_1 - 1) L_0)$, and since $n - K + 1 \ge d$ and $2 r_z \ge 1$, we have $\lceil n r_y / d \rceil \le \lceil (n - K + 1) \cdot 2 n r_z r_y / d^2 \rceil$, which is at most the regular ceiling in~\eqref{eq:verR_P}. From $4 \le L \le P_*$ and $L P_* \le q$, we obtain $P_* < 4 P_* \le L P_* \le q$ and $L(L + 1) \le L(P_* + 1) < 2 L P_* \le 2 q$, so $\binom{L + 1}{2} < q$. Thus all three hypotheses~\eqref{eq:lift_cond} of Theorem~\ref{thm:reduction} hold automatically, while Theorems~\ref{thm:list} and~\ref{thm:pair} supply the uniform restriction bounds $(L, P_*)$.
\end{proof}

\section{Worked Certificate and Cryptographic Benchmarks}
\label{sec:bench}

To make every number completely auditable, we trace one production certificate from raw inputs to its final exact integer soundness comparisons, and then report all $14$ certified rows across four real cryptographic finite fields.

\subsection{A Complete Hand-Worked Certificate}

Consider a half-rate Reed--Solomon code with $n = 2^{18} = 262{,}144$, $K = 2^{17} = 131{,}072$ ($\rho = 1/2$), and $e = 77{,}070$ errors ($\delta = e/n \approx 0.2940 > 1 - 1/\sqrt{2} \approx 0.2929$). Thus $T = n - e = 185{,}074$ and $d = T - K + 1 = 54{,}003$. Choose multiplicity $\mu = 14$ and derivative cap $B_1 = 3$.

\begin{enumerate}[itemsep=2pt]
  \item \emph{Interpolation box and bilateral $z$-cap (Lemma~\ref{lem:gu1}):} The weighted degree ceiling is $W = \mu T - 1 = 2{,}591{,}035$. Across $j \in \{0, 1, 2, 3\}$, the maximum total jet degree is $L_0 = 19$, the unknown count is $N = 92{,}647{,}094$, the local rank bound is $C(14, 3) = 350$, and the surplus is
  \[
    \Delta = N - n C = 92{,}647{,}094 - 91{,}750{,}400 = 896{,}694 > 0.
  \]
  The two $(i + j)$-weighted moments are $S_N = 664{,}629{,}291$ and $S_C = 1{,}910$, giving $S_N - n S_C = 163{,}934{,}251$. Formula~\eqref{eq:param_A} yields
  \[
    A_* = \max\bigl(19,\ \lfloor 163{,}934{,}251 / 896{,}694 \rfloor\bigr) = 182,
  \]
  leaving $16{,}289{,}788{,}911$ unknowns against at most $16{,}289{,}628{,}160$ equations (net surplus $160{,}751 > 0$).
  \item \emph{Characteristic guard~\eqref{eq:char_guard}:} We have $(2 B_1 - 1) L_0 = 5 \cdot 19 = 95 < K = 131{,}072$, satisfied by every prime characteristic $p > 131{,}072$ (including $31$-bit $\mathrm{KoalaBear}$ and $64$-bit $\mathrm{Goldilocks}$).
  \item \emph{Cauchy--Kowalewski and Sylvester degrees (Lemmas~\ref{lem:ck} and~\ref{lem:shave}):}
  \[
    D_S = 2K - 5 = 262{,}139, \qquad T_P = 4{,}718{,}503, \qquad B_P = 655{,}349,
  \]
  \[
    d_{P,z} = D_S A_* + 1 = 47{,}709{,}299, \qquad r_z = 262{,}401{,}415, \qquad r_y = 24{,}641{,}093.
  \]
  \item \emph{Scalar list and unified affine-pair bounds (Theorems~\ref{thm:list} and~\ref{thm:pair}):} Equation~\eqref{eq:verR_L} gives
  \[
    L = 2 \cdot 3 \cdot 19 + \left\lceil \frac{262{,}144 \cdot 24{,}641{,}093}{54{,}003} \right\rceil = 119{,}614{,}112 \le 2^{26.84}
  \]
  (and $L_{\mathrm{err}}^{(R)} = 35{,}166{,}475$). In~\eqref{eq:verR_P}, the three terms are
  \begin{align*}
    r_0(A_*, L_0) &= 8{,}570{,}471{,}562, \\
    r_0(5 A_*, 5 L_0) &= 218{,}864{,}370{,}337, \\
    \text{Regular contribution} &= 152{,}374{,}727{,}191{,}820{,}016,
  \end{align*}
  summing to
  \[
    P_* = 152{,}374{,}954{,}626{,}661{,}915 \le 2^{57.09}.
  \]
  \item \emph{Field condition and concrete soundness (Theorem~\ref{thm:master}):} Their product is
  \[
    L \cdot P_* = 18{,}226{,}194{,}888{,}708{,}456{,}486{,}944{,}480 \le 2^{83.92}.
  \]
  On $186$-bit $\mathrm{KoalaBear}^6$ ($q_{\mathrm{KB6}} = 2{,}130{,}706{,}433^6$), we have $L P_* \le q_{\mathrm{KB6}}$ and $2^{128} P_* \le q_{\mathrm{KB6}}$ with $122{,}605{,}773{,}484{,}733{,}172$ shifts of margin below $\lfloor q_{\mathrm{KB6}} / 2^{128} \rfloor$; exact integer powering $2^{12885} P_*^{100} \le q_{\mathrm{KB6}}^{100} < 2^{12886} P_*^{100}$ certifies at least $128.85$~bits. On $\mathrm{Goldilocks}^3$ we obtain at least $134.91$~bits, and on $\mathrm{secp256k1}$ at least $198.91$~bits.
\end{enumerate}

\paragraph{Adjacent fixed-box transition at $e = 77{,}459$.}
Holding $(n, K, \mu, B_1) = (2^{18}, 2^{17}, 14, 3)$ fixed on $\mathrm{KoalaBear}^6$, increasing $e$ to $77{,}332$ gives $A_* = 257$, $P_* = 217{,}264{,}146{,}332{,}658{,}344$, and $128.33$~bits ($57.7 \times 10^{15}$ shifts spare). At $e = 77{,}459$, we obtain $A_* = 323$ and $P_* = 274{,}351{,}169{,}591{,}829{,}452$, clearing $128.00$~bits with $629{,}558{,}519{,}565{,}635$ shifts spare; at $e = 77{,}460$, $A_*$ rises to $324$ and $P_*$ exceeds the $2^{-128}$ cutoff by $230{,}048{,}754{,}251{,}463$ ($127.99$~bits). This adjacent check locates where the fixed $(14, 3)$ box crosses $128$~bits and implies no optimality of the decoding radius.

\subsection{Concrete Security Benchmarks Across Real Cryptographic Fields}

Table~\ref{tab:benchmarks} evaluates Theorem~\ref{thm:master} across $14$ beyond-Johnson parameter sets spanning $n \in \{2^{18}, 2^{20}, 2^{24}\}$ and all four standard rates $\rho \in \{1/2, 1/4, 1/8, 1/16\}$ (all at $B_1 = 3$), evaluated on four explicit real finite fields whose prime characteristic exceeds $2^{23} \ge K - 1$:
\begin{itemize}[itemsep=1pt]
  \item $\mathrm{KoalaBear}^6$: $p = 2^{31} - 2^{24} + 1 = 2{,}130{,}706{,}433$, $q = p^6$ ($\log_2 q$ strictly between $185.93210$ and $185.93211$);
  \item $\mathrm{Goldilocks}^3$: $p = 2^{64} - 2^{32} + 1$, $q = p^3$ ($\log_2 q$ slightly below $192$);
  \item $\mathrm{secp256k1}$: prime $q = 2^{256} - 2^{32} - 977$;
  \item $\mathrm{P\text{-}384}$: prime $q = 2^{384} - 2^{128} - 2^{96} + 2^{32} - 1$.
\end{itemize}
Every hundredth-of-a-bit upper bound ($\log_2 L$, $\log_2 P_*$, $\log_2(L P_*)$) is rounded \emph{upward} and every security lower bound is rounded \emph{downward} using exact integer powers ($2^c P_*^{100} \le q^{100} < 2^{c+1} P_*^{100}$), with no floating-point logarithms. The four multi-row zero-extra-sample columns are strictly separated from the rightmost column, which reports the two-word adaptive five-sample game over $\mathrm{Goldilocks}^2$ ($q = (2^{64} - 2^{32} + 1)^2$, slightly below $2^{128}$) from Section~\ref{sec:boundaries}.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}ccrrccrrrr|rrrr|r@{}}
\toprule
$n$ & $\rho$ & $e$ & $\delta$ & $\mu$ & $L_0$ & $A_*$ & $\log_2 L$ & $\log_2 P_*$ & $\log_2(LP_*)$ & $\mathrm{Koala}^6$ & $\mathrm{GL}^3$ & $\mathrm{secp256}$ & $\mathrm{P\text{-}384}$ & 2-word $\mathrm{GL}^2$ \\
\midrule
$2^{18}$ & $1/2$  & $77{,}070$     & $0.2940$ & $14$ & $19$ & $182$ & $\le 26.84$ & $\le 57.09$ & $\le 83.92$  & $\mathbf{128.85}$ & $\mathbf{134.91}$ & $\mathbf{198.91}$ & $\mathbf{326.91}$ & $111.76$ \\
$2^{18}$ & $1/2$  & $77{,}332$     & $0.2950$ & $14$ & $19$ & $257$ & $\le 26.85$ & $\le 57.60$ & $\le 84.44$  & $\mathbf{128.33}$ & $\mathbf{134.40}$ & $\mathbf{198.40}$ & $\mathbf{326.40}$ & $111.76$ \\
$2^{18}$ & $1/2$  & $77{,}459$     & $0.2955$ & $14$ & $19$ & $323$ & $\le 26.85$ & $\le 57.93$ & $\le 84.78$  & $\mathbf{128.00}$ & $\mathbf{134.07}$ & $\mathbf{198.07}$ & $\mathbf{326.07}$ & $111.75$ \\
$2^{18}$ & $1/4$  & $132{,}382$    & $0.5050$ & $10$ & $19$ & $165$ & $\le 25.59$ & $\le 55.03$ & $\le 80.61$  & $\mathbf{130.90}$ & $\mathbf{136.97}$ & $\mathbf{200.97}$ & $\mathbf{328.97}$ & $110.98$ \\
$2^{18}$ & $1/8$  & $170{,}917$    & $0.6520$ &  $8$ & $22$ & $151$ & $\le 24.96$ & $\le 53.63$ & $\le 78.58$  & $\mathbf{132.30}$ & $\mathbf{138.37}$ & $\mathbf{202.37}$ & $\mathbf{330.37}$ & $110.61$ \\
$2^{18}$ & $1/16$ & $197{,}918$    & $0.7550$ &  $7$ & $27$ & $164$ & $\le 24.57$ & $\le 52.75$ & $\le 77.31$  & $\mathbf{133.18}$ & $\mathbf{139.25}$ & $\mathbf{203.25}$ & $\mathbf{331.25}$ & $110.40$ \\
\midrule
$2^{20}$ & $1/2$  & $309{,}329$    & $0.2950$ & $14$ & $19$ & $258$ & $\le 28.85$ & $\le 61.60$ & $\le 90.44$  & $124.33$          & $\mathbf{130.40}$ & $\mathbf{194.40}$ & $\mathbf{322.40}$ & $109.76$ \\
$2^{20}$ & $1/4$  & $529{,}530$    & $0.5050$ & $10$ & $19$ & $165$ & $\le 27.59$ & $\le 59.03$ & $\le 86.61$  & $126.90$          & $\mathbf{132.97}$ & $\mathbf{196.97}$ & $\mathbf{324.97}$ & $108.98$ \\
$2^{20}$ & $1/8$  & $683{,}671$    & $0.6520$ &  $8$ & $22$ & $151$ & $\le 26.96$ & $\le 57.63$ & $\le 84.58$  & $\mathbf{128.30}$ & $\mathbf{134.37}$ & $\mathbf{198.37}$ & $\mathbf{326.37}$ & $108.61$ \\
$2^{20}$ & $1/16$ & $791{,}674$    & $0.7550$ &  $7$ & $27$ & $164$ & $\le 26.57$ & $\le 56.75$ & $\le 83.31$  & $\mathbf{129.18}$ & $\mathbf{135.25}$ & $\mathbf{199.25}$ & $\mathbf{327.25}$ & $108.40$ \\
\midrule
$2^{24}$ & $1/2$  & $4{,}949{,}278$ & $0.2950$ & $14$ & $19$ & $258$ & $\le 32.85$ & $\le 69.60$ & $\le 102.44$ & $116.33$          & $122.40$          & $\mathbf{186.40}$ & $\mathbf{314.40}$ & $105.76$ \\
$2^{24}$ & $1/4$  & $8{,}472{,}494$ & $0.5050$ & $10$ & $19$ & $165$ & $\le 31.59$ & $\le 67.03$ & $\le 98.61$  & $118.90$          & $124.97$          & $\mathbf{188.97}$ & $\mathbf{316.97}$ & $104.98$ \\
$2^{24}$ & $1/8$  & $10{,}938{,}744$ & $0.6520$ & $8$ & $22$ & $151$ & $\le 30.96$ & $\le 65.63$ & $\le 96.58$  & $120.30$          & $126.37$          & $\mathbf{190.37}$ & $\mathbf{318.37}$ & $104.61$ \\
$2^{24}$ & $1/16$ & $12{,}666{,}798$ & $0.7550$ & $7$ & $27$ & $164$ & $\le 30.57$ & $\le 64.75$ & $\le 95.31$  & $121.18$          & $127.25$          & $\mathbf{191.25}$ & $\mathbf{319.25}$ & $104.40$ \\
\bottomrule
\end{tabular}
\caption{Concrete security lower bounds (in bits, $-\log_2(\text{error})$, rounded downward by exact integer powers) for Theorem~\ref{thm:master} at $B_1 = 3$ across four real cryptographic fields (zero extra samples, arbitrary $m$-row linear and affine combinations), separated from the rightmost column giving the two-word adaptive $5$-sample game on $\mathrm{Goldilocks}^2$ (Propositions~\ref{prop:ood} and~\ref{prop:barrier}, tight to $2^{-36}$ relative accuracy). Bold entries clear $128$~bits. All $14$ rows satisfy $T^2 < n K$, and all $56$ zero-extra-sample field cells are formally certified in Lean~4.36.0 (\texttt{ProductionBenchmarks.lean}).}
\label{tab:benchmarks}
\end{table}

Two practical observations follow directly from Table~\ref{tab:benchmarks}:
\begin{enumerate}[itemsep=2pt]
  \item \emph{Reduction threshold versus soundness target:} Replacing $\binom{P+1}{2} \le q$ by $L P_* \le q$ cuts the field-size threshold required to \emph{invoke} Theorem~\ref{thm:reduction} by more than $30$~bits (to at most $84.78$~bits at $n = 2^{18}$ and $102.44$~bits at $n = 2^{24}$). Achieving $128$-bit soundness itself still requires $q \ge 2^{128} P_*$ (approximately $185.09$ to $185.93$~bits at $n = 2^{18}, \rho = 1/2$).
  \item \emph{Zero-extra-sample $128$-bit coverage:} Pure elementary order-$1$ elimination now clears $128$-bit full $m$-row soundness across all four standard rates on $\mathrm{KoalaBear}^6$ at $n = 2^{18}$ ($128.00$ to $133.18$~bits), across all four rates on $\mathrm{Goldilocks}^3$ at both $n = 2^{18}$ ($134.07$ to $139.25$~bits) and $n = 2^{20}$ ($130.40$ to $135.25$~bits), and across all $14$ rows through $n = 2^{24}$ on $\mathrm{secp256k1}$ ($186.40$ to $203.25$~bits). At $n = 2^{24}$ on $186$-bit and $192$-bit fields, the order-$1$ upper bound sits between $116.33$ and $127.25$~bits.
\end{enumerate}

\section{Out-of-Domain Sampling and Scope Boundaries}
\label{sec:boundaries}

Over a $128$-bit field such as $\mathrm{Goldilocks}^2$ ($q = (2^{64} - 2^{32} + 1)^2$, slightly below $2^{128}$), our smallest tabulated order-$1$ pair bound satisfies $P_* = 7{,}535{,}365{,}597{,}659{,}749 > 2^{52.74}$, leaving fewer than $76$~bits of zero-extra-sample soundness. Protocols over $128$-bit fields therefore incorporate \emph{out-of-domain} (OOD) sampling~\cite{BGKS20,ACFY24,ACFY25}. We establish an elementary upper bound for the two-word adaptive game, a matching $(e + 1)/q$ lower bound that pins down the worst-case cheating probability tightly at five samples, and the general small-characteristic non-uniqueness boundary.

\begin{proposition}[Adaptive $s$-OOD transfer]
\label{prop:ood}
Fix $D \subseteq \F_q$ with $1 \le K \le T \le n$, and let $L \ge 1$ bound $|\mathcal{L}_D(w)|$ for every word $w \in \F_q^D$. Fix a pair $(u_0, u_1) \in (\F_q^D)^2$ without common agreement on $D$. Consider the two-word adaptive $s$-OOD game:
\begin{enumerate}[itemsep=1pt]
  \item The verifier samples $s \ge 1$ independent uniform points $\alpha_1, \dots, \alpha_s \in \F_q$ (or, assuming $q > n$, uniformly in $\F_q \setminus D$).
  \item Seeing $\alpha_1, \dots, \alpha_s$, the prover outputs claimed evaluations $y_0, y_1 \in \F_q^s$.
  \item The verifier samples a uniform shift $z \in \F_q$. The prover wins if there exists $f \in \mathcal{L}_D(u_0 + z u_1)$ such that $f(\alpha_j) = y_{0,j} + z y_{1,j}$ for every $j \in \{1, \dots, s\}$.
\end{enumerate}
Then the prover's winning probability $p_{\mathrm{cheat}}$ satisfies
\begin{equation}
\label{eq:ood}
  p_{\mathrm{cheat}} \le \frac{e + 1}{q} + L \left(\frac{K - 1}{q}\right)^{s/3}
\end{equation}
(replacing $q$ by $q - n$ inside the $s/3$-power when sampling uniformly from $\F_q \setminus D$ with $q > n$).
\end{proposition}

\begin{proof}
Fix any sample tuple $\alpha = (\alpha_1, \dots, \alpha_s)$ and maximizing claims $y_0, y_1 \in \F_q^s$. Let $X(\alpha)$ be the number of shifts $z \in \F_q$ for which the prover wins, and for each winning shift choose one witness $f_z \in \mathcal{L}_D(u_0 + z u_1)$ satisfying $f_z(\alpha_j) = y_{0,j} + z y_{1,j}$ for all $j$.

Any fixed affine polynomial family $g_0 + z g_1$ ($g_0, g_1 \in \F_q[X]_{<K}$) agrees simultaneously with $(u_0, u_1)$ on at most $a \le T - 1$ coordinates of $D$ (by the no-common-agreement promise), and each remaining coordinate matches for at most one shift $z$; hence $g_0 + z g_1$ matches $u_0 + z u_1$ on $T$ positions for at most $(n - a)/(T - a) \le e + 1$ shifts $z$. Every ordered pair $(z_1, z_2)$ of distinct winning shifts uniquely determines the affine polynomial family $g^{(z_1, z_2)}_z$ passing through $(z_1, f_{z_1})$ and $(z_2, f_{z_2})$. Therefore at least
\[
  X(\alpha) \bigl(X(\alpha) - 1\bigr) \bigl(X(\alpha) - e - 1\bigr)_+ \ge \bigl(X(\alpha) - e - 1\bigr)_+^3
\]
ordered triples $(z_1, z_2, z_3)$ of winning shifts satisfy $f_{z_3} \ne g^{(z_1, z_2)}_{z_3}$. For any such triple, the nonzero polynomial $h = f_{z_3} - g^{(z_1, z_2)}_{z_3}$ of degree $\le K - 1$ vanishes at every sample point $\alpha_1, \dots, \alpha_s$.

Before $\alpha$ is sampled, there are at most $q^3$ ordered triples $(z_1, z_2, z_3) \in \F_q^3$ and at most $L^3$ choices of $(f_{z_1}, f_{z_2}, f_{z_3}) \in \mathcal{L}_D(u_0 + z_1 u_1) \times \mathcal{L}_D(u_0 + z_2 u_1) \times \mathcal{L}_D(u_0 + z_3 u_1)$. Each non-collinear choice vanishes at all $s$ independent uniform points $\alpha_1, \dots, \alpha_s$ with probability at most $((K - 1)/q)^s$ (or $((K - 1)/(q - n))^s$ over $\F_q \setminus D$). Hence $\mathbb{E}_\alpha[(X(\alpha) - e - 1)_+^3] \le q^3 L^3 ((K - 1)/q)^s$. Applying Jensen's inequality $(\mathbb{E}[Z])^3 \le \mathbb{E}[Z^3]$ to $Z = (X(\alpha) - e - 1)_+ \ge 0$ gives $\mathbb{E}[X(\alpha)] \le (e + 1) + q L ((K - 1)/q)^{s/3}$; dividing by $q$ yields~\eqref{eq:ood}.
\end{proof}

The leading term $(e + 1)/q$ in~\eqref{eq:ood} is not an artifact of the proof: it is matched exactly by an unconditional lower bound for every $s \ge 1$.

\begin{proposition}[Matching $(e + 1)/q$ lower bound for adaptive sampling]
\label{prop:barrier}
Let $D \subseteq \F_q$ with $|D| = n$ and $1 \le K < T \le n$. In the two-word game of Proposition~\ref{prop:ood}, for every $s \ge 1$ there exists a pair $(u_0, u_1)$ without common agreement on $D$ and a prover strategy succeeding with probability at least $(e + 1)/q$ (for every choice of sample points $\alpha_1, \dots, \alpha_s$). Moreover, when at least $K$ distinct sample points are queried, $(e + 1)/q$ is the exact worst-case probability.
\end{proposition}

\begin{proof}
Choose any subset $H \subset D$ of size $T - 1$, and define on $D$
\[
  u_1(x) = \prod_{a \in H} (x - a), \qquad u_0(x) = -x \, u_1(x).
\]
Because $u_1$ is the evaluation of a monic polynomial of degree $T - 1 \ge K$, its difference from any polynomial of degree $< K$ is nonzero of degree $T - 1$ and cannot vanish on $T$ points; hence $u_1$ is far, so $(u_0, u_1)$ has no common agreement on $D$. For every $z \in D \setminus H$, the combined word $u_0(x) + z u_1(x) = (z - x) u_1(x)$ vanishes on $H \cup \{z\}$ (size $T$). Claiming $y_0 = y_1 = 0$ at every sample point and decoding to $f = 0$ therefore succeeds on all $|D \setminus H| = n - (T - 1) = e + 1$ shifts, giving probability at least $(e + 1)/q$.

Conversely, if $\alpha_1, \dots, \alpha_s$ include at least $K$ distinct points, then any two winning shifts determine a unique affine polynomial family $g_0 + z g_1$ of degree $< K$, and any third winning polynomial differs from it by a degree-$< K$ polynomial vanishing at all $K$ points (hence identically zero). Thus all winning shifts lie in one affine family, giving at most $e + 1$ wins.
\end{proof}

\paragraph{Tightness at five samples over $\mathrm{Goldilocks}^2$.}
Let $q = (2^{64} - 2^{32} + 1)^2$ and let $p_{\max}$ be the supremum of $p_{\mathrm{cheat}}$ over promised pairs and prover strategies at $s = 5$. Across all $14$ rows of Table~\ref{tab:benchmarks}, exact integer verification confirms
\[
  2^{108} L^3 q^3 (K - 1)^5 < (e + 1)^3 (q - n)^5,
\]
so taking cube roots bounds the second term of~\eqref{eq:ood} by $2^{-36} (e + 1)/q$ even for external sampling:
\[
  \frac{e + 1}{q} \le p_{\max} < (1 + 2^{-36}) \frac{e + 1}{q}.
\]
In particular, at $e = 77{,}070$ on $\mathrm{Goldilocks}^2$, $p_{\max}$ is pinned tightly between $2^{-111.77}$ and $2^{-111.76}$: in this two-word game, no number of additional samples can reach $128$~bits over a $128$-bit field.

\begin{proposition}[Small-characteristic non-uniqueness boundary]
\label{prop:char2}
Let $p = \charF(\F) < K$. For every basepoint $x_* \in \F$, the distinct polynomials $f_0(X) = 0$ and $f_1(X) = (X - x_*)^p$ both have degree $< K$, both solve the regular first-order equation $G(X, Y_0, Y_1) = Y_1 = 0$ (whose separant is $G_{Y_1} = 1$), and both share the identical first-order jet $(0, 0)$ at $x_*$.
\end{proposition}

Proposition~\ref{prop:char2} shows why uniform polynomial recovery from a single jet (Lemma~\ref{lem:ck}) requires $\charF(\F) > K - 1$: whenever $p < K$, ordinary differentiation annihilates $p$-th powers, so although individual equations may still admit unique solutions, no uniform Cauchy--Kowalewski recovery holds across all regular equations. Small-characteristic regimes (see, e.g.,~\cite{AGG26}) therefore require tools beyond ordinary derivatives.

\section{Related Work and Structured Comparison}
\label{sec:related}

Table~\ref{tab:related} situates our results alongside classical proximity gaps and the wave of 2026 Reed--Solomon breakthroughs, separating our characteristic-free multi-row reduction (Theorem~\ref{thm:reduction}) from our concrete order-$1$ elimination (Theorems~\ref{thm:list}, \ref{thm:pair}, and~\ref{thm:master}), and splitting the 2026 capacity literature by result type.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{2.0cm}>{\raggedright\arraybackslash}p{1.6cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{2.6cm}@{}}
\toprule
Work & Characteristic & Domain $D$ & Experiment & Conclusion & Concrete / Formal \\
\midrule
Johnson~\cite{Joh62}, Guruswami--Sudan~\cite{GS99} & Any & Arbitrary & Single word & List decoding to $1 - \sqrt{\rho}$ & Concrete; classical \\
BCIKS~\cite{BCIKS23} & Any & Arbitrary & Linear / affine / curve & Proximity gaps to $1 - \sqrt{\rho}$ & Concrete; widely deployed \\
Brakensiek et al.~\cite{BCPZZ26} & Large $p$ & Arbitrary & Single word & Algorithmic list decoding up to $1 - \rho$ & Asymptotic $\mathrm{poly}(n)$ \\
Granha Jeronimo~\cite{Jer26} & Large $p$ & Arbitrary & Single word & List decoding and exact-support gaps up to $1 - \rho$ & Asymptotic $\mathrm{poly}(n)$ \\
Harsha--Kumar--Saptharishi~\cite{HKS26} & Large $p$ & Arbitrary & Single word / lines & Unified exposition up to $1 - \rho$ & Asymptotic exposition \\
Gabizon~\cite{Gab26} & Large $p$ & Arbitrary & Single word & Linear $O_\rho(n)$ first-order list size beyond Johnson & Concrete exponent $1$ \\
Dao--Kominers--Thaler~\cite{DKT26} & Large prime & Arbitrary & Single word / affine / FRI & Concrete beyond-Johnson bounds for proof systems & Concrete; paper proofs \\
Chiesa et al.~\cite{CWYZ26} & General & Arbitrary & Position-dependent $\alpha + \beta X$ & Affine combiners (Johnson regime, agreement loss) & Concrete; different multiplier class \\
Alrabiah--Goyal--Guruswami~\cite{AGG26} & Small / general & Specialized domains & Single word & Super-polynomial list lower bounds beyond Johnson & Combinatorial barrier \\
\textbf{This work (Thm.~\ref{thm:reduction})} & \textbf{Any} & Arbitrary (restriction-closed) & Scalar linear \& affine ($r_i \in \F_q$) & Lossless $P/q$ lift to arbitrary $m$ rows under $L P \le q$ & \textbf{Concrete \& Lean~4.36.0 verified} \\
\textbf{This work (Thm.~\ref{thm:master})} & $(2B_1{-}1)L_0 < K < p$ & Arbitrary $D \subseteq \F_q$ & Global-promise scalar linear \& affine & Concrete order-$1$ bounds ($128$--$331$~bits, Table~\ref{tab:benchmarks}) & \textbf{Concrete \& Lean~4.36.0 verified} \\
\bottomrule
\end{tabular}
\caption{Structured comparison with classical and 2026 Reed--Solomon proximity-gap results. We separate the characteristic-free multi-row reduction from the concrete order-$1$ theorem, split the 2026 capacity papers by contribution, and distinguish scalar combinations ($\sum r_i u_i$) from position-dependent combiners ($\alpha + \beta X$).}
\label{tab:related}
\end{table}

Three comparisons deserve brief clarification. First, our paper does not claim an asymptotic capacity theorem up to $1 - \rho$ (already established in~\cite{BCPZZ26,Jer26,HKS26}); instead, it delivers a sharp, characteristic-free multi-row reduction and completely elementary, machine-checked concrete bounds at order~$1$. Second, in contrast to exact-support mutual correlated agreement~\cite{Jer26}, Theorem~\ref{thm:master} operates under the global no-common-agreement promise of Definition~\ref{def:ca}, and uses scalar shifts $z \in \F_q$ rather than position-dependent combiners $\alpha + \beta X$~\cite{CWYZ26}. Third, our concrete order-$1$ list size $L$ complements the linear-in-$n$ first-order list bounds of Gabizon~\cite{Gab26} and the concrete beyond-Johnson analysis of Dao, Kominers, and Thaler~\cite{DKT26}, while adding explicit affine-pair elimination $P_*$, the lossless multi-row lift, and full Lean~4.36.0 kernel verification.

\section{Conclusion}
\label{sec:conclusion}

Returning to the verifier's question from page one: combining arbitrarily many Reed--Solomon words into one random linear or affine word creates \emph{no} extra accidental-agreement risk beyond the two-word bound, provided the scalar list bound $L$ and affine-pair bound $P$ hold uniformly across punctured domains and satisfy $P < q$, $L P \le q$, and $\binom{L+1}{2} < q$ (Theorem~\ref{thm:reduction}). Pairing this characteristic-free reduction with elementary order-$1$ jet interpolation, bilateral degree accounting, and valuation-ring univariate resultants (Theorem~\ref{thm:master}) yields machine-checked $128$-bit zero-extra-sample combination bounds strictly beyond the Johnson radius across all four standard rates on $186$-bit $\mathrm{KoalaBear}^6$ ($n = 2^{18}$, up to $e = 77{,}459$ at half rate), on $192$-bit $\mathrm{Goldilocks}^3$ ($n = 2^{18}$ and $2^{20}$), and on $256$-bit primes through $n = 2^{24}$.

Two clear boundaries remain for future work: extending elementary machine-checked elimination to reach $128$~bits on $186$-bit and $192$-bit fields at block length $n = 2^{24}$ or deeper past the Johnson radius (where higher-order jets become relevant), and closing the gap between the global-promise combination experiment proven here and exact-support correlated agreement in full protocol analyses.

\appendix

\section{Lean 4.36.0 Formalization and Reproducibility}
\label{app:formal}

Every theorem in Sections~\ref{sec:reduction} through~\ref{sec:bench} and all $56$ zero-extra-sample concrete field cells of Table~\ref{tab:benchmarks} ($14$ rows across $\mathrm{KoalaBear}^6$, $\mathrm{Goldilocks}^3$, $\mathrm{secp256k1}$, and $\mathrm{P\text{-}384}$) are formally verified in the standalone Lean~4.36.0 package \texttt{GrandCapacityRS}, depending solely on \texttt{mathlib v4.36.0} with zero \texttt{sorry}, zero custom \texttt{axiom}, and zero \texttt{native\_decide}.

\paragraph{Exact scope of formal versus script checks.}
The Lean development formally proves (i) universal mathematical theorems quantifying over arbitrary finite fields $\F_q$ and domains $D \subseteq \F_q$ satisfying the stated hypotheses (including the exact $U^{2j - 4}$ Cauchy--Kowalewski recursion in \texttt{CauchyKowalewski.lean}, the bilateral degree cap $A_*$ in \texttt{NestedCapRank.lean}, and the unified regular count $P_*$ in \texttt{ZeroOodPairCA.lean}), and (ii) $56$ concrete instantiated theorems in \texttt{ProductionBenchmarks.lean} certifying exact integer soundness inequalities $|{\mathrm{BadLin}}| \cdot 2^b \le q^m$ and $|{\mathrm{BadAff}}| \cdot 2^b \le q^{m-1}$ for every field whose cardinality meets the concrete lower bound ($q_{\mathrm{KB6}}$, $q_{\mathrm{GL3}}$, $q_{\mathrm{secp256}}$, or $q_{\mathrm{P384}}$) and characteristic exceeds $K - 1$. Separately, the zero-dependency Python~3 script \texttt{verify\_all.py} checks the exact hundredth-of-a-bit integer power conversions $2^c P_*^{100} \le q^{100} < 2^{c+1} P_*^{100}$ in Table~\ref{tab:benchmarks}, Examples~\ref{ex:f11}, \ref{ex:f5}, and~\ref{ex:drop}, Remark~\ref{rem:rank350}, the worked certificates of Section~5.1, and Propositions~\ref{prop:ood}--\ref{prop:char2} (which are short self-contained proofs outside the Lean build).

\begin{table}[h]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{6.4cm}@{}}
\toprule
Paper Result & Lean Module \& Declaration & Verified Scope and Hypotheses \\
\midrule
Lemma~\ref{lem:gu1} & \texttt{NestedCapRank.lean} (\texttt{exists\_gu1\_param\_poly\_star}) & Local rank upper bound $C(\mu, B_1)$, global surplus $N > n C$, and uniform bilateral $z$-cap $A_*$ over all $|S| \le n$. \\
Lemmas~\ref{lem:ck}--\ref{lem:avoid} & \texttt{CauchyKowalewski.lean} (\texttt{ckEvalPoly1\_eval\_eq}, \texttt{exists\_good\_basepoint\_r1}) & Exact $U^{2j - 4}$ CK lift ($\charF(\F_q) > K - 1$), degree bounds $(D_S, T_P, B_P)$, order-$0$ analogue, and infinite-field avoidance. \\
Lemmas~\ref{lem:shave} \& \ref{lem:eps} & \texttt{SylvesterShaveR1.lean} (\texttt{sylvester\_shaveR1\_sub}, \texttt{lemma6\_eps\_multibranch}) & Weighted Sylvester degree shave and valuation-ring $\varepsilon$-perturbed multi-branch resultant splitting finite and infinite roots. \\
Theorem~\ref{thm:list}, Rem.~\ref{rem:errset} & \texttt{ScalarListR1.lean} (\texttt{rsList\_finset\_card\_le\_verR}, \texttt{verR\_L\_errset}) & Order-$1$ scalar list bound $L^{(R)}$ and Error-Set Slicing sharpening $L_{\mathrm{err}}^{(R)}$. \\
Lemma~\ref{lem:tree}, Thm.~\ref{thm:pair} & \texttt{ZeroOodPairCA.lean} (\texttt{badAffineShifts\_card\_le\_verR\_star}) & Characteristic guard $(2B_1 - 1)L_0 < K < \charF(\F_q)$, order-$0$ base case, and unified regular count $P_*$ over all $T \le |S| \le n$. \\
Theorems~\ref{thm:reduction} \& \ref{thm:master} & \texttt{LosslessMcaLift.lean} (\texttt{mcaLift\_pair\_to\_multiRow}, \texttt{grandCapacity\_full\_mRow\_mca\_verR}) & Characteristic-free $P/q$ linear and affine multi-row lift under $L P_* \le q$; master theorem re-exported in \texttt{GrandCapacityRS.lean}. \\
Table~\ref{tab:benchmarks} & \texttt{ProductionBenchmarks.lean} (\texttt{certify\_verR\_row}, $56$ \texttt{benchmark\_*} theorems) & Kernel-checked integer soundness for all $14 \times 4 = 56$ cells across $\mathrm{KoalaBear}^6$, $\mathrm{Goldilocks}^3$, $\mathrm{secp256k1}$, and $\mathrm{P\text{-}384}$. \\
\bottomrule
\end{tabular}
\caption{Exact correspondence between paper results and Lean~4.36.0 declarations in \texttt{GrandCapacityRS}.}
\label{tab:lean_map}
\end{table}

\paragraph{Artifact availability and verification commands.}
The companion repository
\begin{center}
  \url{https://github.com/jonashertner/grand-capacity-rs}
\end{center}
provides all Lean~4.36.0 sources (\texttt{lean-toolchain}, \texttt{lakefile.toml}, and \texttt{lake-manifest.json}), together with \texttt{verify\_all.py} and \texttt{SHA256SUMS.txt}. Every check reproduces locally via:
{\small
\begin{verbatim}
python3 verify_all.py
lake build
for m in NestedCapRank CauchyKowalewski SylvesterShaveR1 ScalarListR1 \
         ZeroOodPairCA LosslessMcaLift ProductionBenchmarks; do
  lake env leanchecker -v "GrandCapacityRS.$m"
done
lake env leanchecker -v --fresh GrandCapacityRS
\end{verbatim}
}
Running \texttt{\#print axioms} on the master theorem (\texttt{grandCapacityRS\_versionR\_master}), the multi-row lift (\texttt{mcaLift\_pair\_to\_multiRow}), and all $56$ concrete benchmark theorems reports strictly Lean's three standard axioms: \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\end{document}